\documentclass[11pt]{article}
\usepackage[a4paper,left=26mm,right=26mm,top=25mm,bottom=25mm,headheight=14pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,microtype,xcolor,tikz}
\definecolor{deep}{RGB}{21,65,97}
\definecolor{rededge}{RGB}{167,38,42}
\definecolor{blueedge}{RGB}{32,82,146}
\definecolor{greenedge}{RGB}{12,110,71}
\usepackage[colorlinks,linkcolor=deep,citecolor=deep,urlcolor=deep,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={The Erdos--Sos conjecture on rainbow triangles},pdfauthor={Bo Ning}}
\allowdisplaybreaks[1]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{conjecture}[theorem]{Conjecture}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\floor}[1]{\lfloor #1\rfloor}
\newcommand{\ceil}[1]{\lceil #1\rceil}
\newcommand{\fin}{\renewcommand{\qedsymbol}{$\blacksquare$}}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\F}{\mathbb F_2^2}
\newcommand{\EE}{\mathbb E}
\newcommand{\Tz}{T^\circ}
\begin{document}
\begin{center}
{\LARGE\bfseries The Erd\H os--S\'os conjecture on rainbow triangles\par}
\vspace{6pt}
{\large Bo Ning\footnotemark[1]\par}
\end{center}
\footnotetext[1]{College of Computer Science \& College of Cryptology and Cyber
Security, Nankai University, Tianjin 300350, P.R. China. E-mail:
\href{mailto:bo.ning@nankai.edu.cn}{\texttt{bo.ning@nankai.edu.cn}}.
Partially supported by the National Natural Science Foundation of China
(No.~12371350).}
\vspace{3pt}
\begin{abstract}
Erd\H os and S\'os conjectured that the maximum number of rainbow
triangles in a three-edge-colouring of $K_n$ is attained by an iterated
balanced blow-up of a properly edge-coloured $K_4$. Balogh, Hu, Lidick\'y,
Pfender, Volec and Young confirmed the conjecture for all sufficiently
large $n$. We give a computer-assisted proof of the conjecture for
every $n$ and characterize all extremal colourings. Moreover, we
establish a sharp stability result for colourings admitting no balanced
proper split.
\end{abstract}

\section{Introduction}\label{intro}

A triangle in an edge-coloured graph is called \emph{rainbow} if its edges
have pairwise distinct colours. Let $F(n)$ denote the maximum number of
rainbow triangles in a three-edge-colouring of the complete graph $K_n$.

In 1972, Erd\H os and Hajnal~\cite[eq.~(20)]{EH} recorded a conjecture of
Erd\H os and S\'os concerning the exact value of $F(n)$. The conjecture
asserts that an extremal colouring can be obtained by iterating a balanced
blow-up of a properly edge-coloured $K_4$. In this construction the four
parts are as equal in size as possible, and the construction is repeated
within each part, with a rainbow triangle used at order three.

More precisely, let $f(0)=f(1)=f(2)=0$, and for $n\ge3$ define
\begin{equation}\label{rec}
 f(n)=\sum_{i=0}^3 f(n_i)+\sum_{0\le i<j<k\le3}n_i n_j n_k,
 \qquad n_i=\floor{(n+i)/4}\quad(0\le i\le3).
\end{equation}
The construction described above gives $F(n)\ge f(n)$.

\begin{conjecture}[Erd\H os and S\'os]\label{conj:erdos-sos}
For every positive integer $n$, we have $F(n)=f(n)$.
\end{conjecture}

In 2017, Balogh, Hu, Lidick\'y, Pfender, Volec and Young~\cite{B}
proved the conjecture for all sufficiently large $n$. In particular,
they established that
\[
                      \lim_{n\to\infty}\frac{F(n)}{\binom n3}=\frac25 .
\]
They also determined the extremal colourings when $n$ is a power of
four. These results did not settle the conjecture for arbitrary $n$.

Erd\H os and Hajnal~\cite{EH} denoted the maximum by $F_3(n)$.
Earlier in the same paper they considered an ordered variant, in which
for $i<j<k$ the edges $ij,jk,ik$ are required to have colours
$1,2,3$, respectively. In the unordered problem all six orders of the
three colours count as rainbow. This distinction changes the graph
on which the recursive construction is based: the ordered problem
leads to three consecutive intervals, whereas the construction for
$F(n)$ starts with four vertices. In 1990 Erd\H os returned to the
question in \emph{Mathematics of Ramsey Theory}~\cite[p.~20, eq.~(24)]{E},
giving the same four-part recurrence and reporting that he and S\'os
had made no progress on it.

All four triangles of a three-edge-coloured $K_4$ are rainbow precisely
when the colouring is proper. In this case each colour forms a perfect
matching. Every three vertices consequently induce a rainbow triangle.

\begin{samepage}
Replace each vertex of a properly coloured $K_4$ by a nonempty set. Denote the four sets by $V_0,V_1,V_2,V_3$. Give every edge between $V_i$ and $V_j$
the colour of $ij$, leaving the edges within each part unrestricted.
We call such a partition a \emph{proper split}. It is \emph{balanced}
if the part sizes differ by at most one. A triangle meeting three
parts is rainbow, whereas a triangle meeting just two parts has two
edges of the same colour. Thus the contribution of the crossing edges
is independent of the four colourings within the parts.
\end{samepage}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,line cap=round]
\foreach \d in {0,6.3}{
 \begin{scope}[shift={(\d,0)}]
 \coordinate (a) at (0,1.55); \coordinate (b) at (2.6,1.55);
 \coordinate (c) at (0,0); \coordinate (d) at (2.6,0);
 \draw[rededge,line width=1.35pt] (a)--(b) (c)--(d);
 \draw[blueedge,line width=1.3pt,dashed] (a)--(c) (b)--(d);
 \draw[greenedge,line width=1.35pt,densely dotted] (a)--(d) (b)--(c);
 \ifdim\d pt=0pt
  \foreach \p/\lab in {a/0,b/1,c/2,d/3}
  \node[draw,fill=white,circle,minimum size=16pt,inner sep=0pt] at (\p) {\small $\lab$};
 \else
  \foreach \p/\lab in {a/0,b/1,c/2,d/3}{
    \filldraw[draw=black,fill=white] (\p) ellipse (.55 and .35);
    \node at (\p) {\small $V_{\lab}$};}
 \fi
 \end{scope}}
\draw[->,thin] (3.65,.775)--(5.03,.775);
\end{tikzpicture}
\caption{A proper split. Each line on the right represents a complete bipartite
graph in the indicated colour.}
\label{fig:split}
\end{figure}

In their paper first circulated in 2014,
Balogh et al.~\cite{B} formulated Conjecture~\ref{conj:erdos-sos}
as their Conjecture~1. Their Conjecture~3 asks whether every
extremal colouring admits a balanced proper split with an extremal
colouring inside each part. The latter assertion would imply the former
by induction. They proved the structural assertion for all sufficiently
large orders and the uniqueness, up to isomorphism, of the iterated
construction at orders $4^k$; they also determined the unique extremal
limit~\cite[Theorems 4--6]{B}.

Let $p_k$ be the probability
that three independent uniform draws from the construction on $4^k$
vertices give a rainbow triangle. Repeated vertices count as a failure.
The three vertices lie in three different parts with probability
$4\cdot3\cdot2/4^3=3/8$, and in a single part with probability
$4/4^3=1/16$. Thus $p_0=0$ and
\[
                p_k=\frac38+\frac{p_{k-1}}{16}
                   =\frac25(1-16^{-k}).
\]
The probability of a repetition tends to zero, so the proportion
of rainbow triangles tends to $2/5$ as well. For comparison, if each
edge is coloured independently and uniformly at random, a given
triangle is rainbow with probability $3!/3^3=2/9$.

Balogh et al.~\cite{B} obtained an upper bound of $0.40005$ on
the limiting density by semidefinite programming. By applying flag
algebras~\cite{R} to extensions of a properly coloured $K_4$, they
found such a $K_4$ relative to which most vertices could be assigned
to four parts. They then established the exact partition for all
sufficiently large $n$.

From the density theorem Balogh et al.~\cite[Corollary 21]{B}
deduced that for \emph{every} $n$,
\[
                         F(n)\le\frac{n^3-n}{15}.
\]
For the proof, replace each vertex of an extremal colouring of $K_n$
by a set of $m=4^k$ vertices carrying the iterated construction.
By~\eqref{rec}, $f(m)=(m^3-m)/15$. Counting triangles in the resulting
colouring gives
\[
                 m^3F(n)+n\,\frac{m^3-m}{15}\le F(nm).
\]
Dividing by $m^3$ and letting $k$ tend to infinity with $n$ fixed,
we obtain $F(n)+n/15\le n^3/15$, as claimed.

This bound is sharp at powers of four. At order six it gives $14$,
whereas the balanced sizes $2,2,1,1$ give only $12$. This difference persists at arbitrarily
large orders. Indeed, both $Q(n)=(n^3-n)/15$ and $f(n)$ satisfy
$u(4s)=4u(s)+4s^3$, whence
\[
              Q(6\cdot4^j)-f(6\cdot4^j)=2\cdot4^j.
\]
If a colouring of $K_6$ with $13$ rainbow triangles existed, placing
a copy of it in each part at depth $j$ would give $4^j$ more rainbow
triangles than the iterated construction on $6\cdot4^j$ vertices.
This linear gain would leave the limiting density unchanged. Nor
would the recurrence for large orders rule it out, since repeated
application of the recurrence eventually reaches orders for which
the values of $F$ still have to be determined.

In a recent preprint, Hou and Zhao~\cite{HZ} give a proof of the
ordered conjecture of Erd\H os and Hajnal for every $n$. In that
problem the analogue of~\eqref{rec} has three nearly equal parts of
orders $a,b,c$ and a single crossing term $abc$.

Another variant prescribes the numbers $R,G,B$ of edges of the three
colours in an arbitrary graph. Chao and Yu~\cite{C} proved the sharp
upper bound $\sqrt{2RGB}$ on the number of rainbow triangles.
See also Balogh, Bradshaw, Garcia and Lidick\'y~\cite{A} for further
proofs and a related result on properly coloured copies of $K_4$.
Equality in the bound of Chao and Yu holds for the blow-up in
Figure~\ref{fig:split} with four equal independent sets. For
$R+G+B=\binom n2$, maximising the same bound gives
$n^3/(6\sqrt3)+O(n^2)$, whereas the leading term here is $n^3/15$.

We prove Conjecture~\ref{conj:erdos-sos} and determine all the exceptions
to Conjecture~3 of Balogh et al.~\cite{B}.

\begin{theorem}\label{main}
For every positive integer $n$, we have $F(n)=f(n)$. For $n\ge4$,
a three-edge-colouring of $K_n$ is extremal if and only if it admits
a balanced proper split with an extremal colouring in each part,
or is one of the four colourings in Table~\ref{exceptions} up to
permutations of the vertices and colours.
\end{theorem}

\begin{table}[ht]
\centering
\caption{The exceptions. Partition the vertices into sets of sizes $a,b$.
Colour both cliques green, the edges of the indicated spanning bipartite
graph red, and the remaining edges blue. Here $P_j$ denotes the path on $j$ vertices.}
\label{exceptions}
\begin{tabular}{ccccc}
\toprule
$n$ & $a$ & $b$ & Red graph & Rainbow triangles\\
\midrule
6 & 3 & 3 & $3K_2$ & 12\\
6 & 3 & 3 & $P_6$ & 12\\
7 & 4 & 3 & $P_7$ & 20\\
8 & 4 & 4 & $C_8$ & 32\\
\bottomrule
\end{tabular}
\end{table}

Each rainbow triangle in Table~\ref{exceptions} has a unique green
edge. Fix the vertex $v$ opposite that edge. Its red and blue neighbours
all belong to the other side of the bipartition, so every choice of
one neighbour of each colour gives a rainbow triangle. If $v$ lies on
the side of order $a$, its red and blue degrees sum to $b$ and differ
by at most one. Their product is $\floor{b^2/4}$. Counting also from
the other side gives
\[
               a\floor{b^2/4}+b\floor{a^2/4}=f(a+b)
\]
in each of the four cases.

The first example
has a blue $6$-cycle spanning all vertices. The others have a connected
red graph. In a proper split each colour graph has exactly two components,
one for each pair of parts joined in that colour. Thus none of the
examples admits a proper split. The two at order six have colour class
sizes $3,6,6$ and $4,5,6$, respectively. Since Construction~2
of~\cite{B} allows arbitrary extremal colourings within the four
parts, Theorem~\ref{main} shows that \cite[Conjecture 3]{B} fails
precisely at the orders $6,7,8$ among $n\ge4$.

The exceptions in Theorem~\ref{main} also affect the existence of
a full recursive decomposition. A similar phenomenon occurs in the
inducibility problem for the pentagon~\cite{L}.

\begin{corollary}\label{iteration}
There exists an extremal colouring of $K_n$ which cannot be obtained
by iterating balanced proper splits down to parts of order at most
three if and only if
\[
                 5\cdot4^j<n<9\cdot4^j
                 \quad\text{for some integer }j\ge0.
\]
\end{corollary}
\begin{proof}
In any proper split we may name the parts as in Figure~\ref{fig:split}.
The red graph has components on $V_0\cup V_1$ and $V_2\cup V_3$.
Indeed all edges between the two parts in either union are red, and
no red edge joins the two unions. Similarly, the blue components have
vertex sets $V_0\cup V_2$ and $V_1\cup V_3$. The four intersections of
a red component with a blue component therefore recover the four parts.
This proves uniqueness as an unordered partition.

For counting purposes, continue splitting sets of order at most
three, allowing empty parts. At each depth the sizes differ by
at most one. This follows by induction, since the children of sets of
orders $s,s+1$ have sizes between $\floor{s/4}$ and $\ceil{(s+1)/4}$.
Writing $n=4^j q+r$ with $0\le r<4^j$, we obtain exactly $r$ sets of
order $q+1$ and $4^j-r$ of order $q$ at depth $j$. At least one of the orders $6,7,8$
occurs among these sizes precisely when $6\le q\le8$, or when $q=5$
and $r>0$. This is equivalent to $5\cdot4^j<n<9\cdot4^j$.

If such a set occurs, put the corresponding exceptional colouring
inside it. This preserves the number of rainbow triangles, since at
each preceding split the contribution of the crossing edges depends
only on the part sizes. Uniqueness forces any alternative construction
to reach the same unsplittable set. Conversely, start with an extremal
colouring and apply Theorem~\ref{main} in each part in turn. All
parts so obtained are extremal. If the process stops at a set of order
at least four, the theorem puts its order in $\{6,7,8\}$, as required.
\end{proof}

We now consider colourings without a balanced proper split. In the
iterated construction, change the colour of one crossing edge. The graph of its new colour becomes connected,
so no proper split remains. Before the change the edge belongs to
about $n/2$ rainbow
triangles meeting three parts. After the change it belongs to about
$n/6$ rainbow triangles meeting two parts. The next theorem shows that, for sufficiently large orders, every
maximiser under this restriction admits a balanced proper split after
recolouring one edge.

For $n\ge4$ let $h(n)$ be $f(n)$ minus the maximum number of rainbow
triangles in a colouring without a balanced proper split.
The correction to $n/3$ depends on how the part sizes are rounded
at successive levels. Define $\delta(1)=0$ and
\begin{equation}\label{digits}
 \delta(n)=\delta\big(\floor{(n+2)/4}\big)+b_{n\bmod 4}
 \quad(n\ge2),\qquad (b_0,b_1,b_2,b_3)=(0,2,2,1).
\end{equation}

\begin{theorem}\label{gap}
For $n\ge9$ we have $h(n)>n/80$. Moreover,
\[
              h(n)=\frac n3-\frac23\delta(n)+O(1).
\]
For all sufficiently large $n$, every colouring maximising the number
of rainbow triangles among those without a balanced proper split can
be given such a split by recolouring a single edge.
\end{theorem}

In particular,
\[
 \frac n3-\frac43\log_4 n-O(1)\le h(n)\le\frac n3+O(1).
\]
Both bounds are attained within a bounded error infinitely often.
Indeed, each step in~\eqref{digits} replaces $n$ by an integer at most
$\ceil{n/4}$ and adds at most two. Thus
$0\le\delta(n)\le2\ceil{\log_4 n}$. For $n=4^j$ all the increments
are zero. At the other extreme, let $a_j=(4^j-1)/3$ for $j\ge1$.
Then $a_1=1$ and $a_j=4a_{j-1}+1$ for $j\ge2$, so
$\delta(a_j)=2(j-1)$ and $\log_4 a_j=j+O(1)$.

Section~\ref{sketch} outlines both proofs. Sections~\ref{setup}--\ref{proofmain}
establish Theorem~\ref{main}, and Section~\ref{stability} proves
Theorem~\ref{gap}. Section~\ref{counts} interprets the six-point
inequality; the certificate and the finite checks appear in
Appendices~\ref{checks} and~\ref{finiteappendix}.

\newpage
\section{Sketch of proofs}\label{sketch}

For Theorem~\ref{main} we argue by induction on $n$. If a colouring has at least $f(n)$ rainbow
triangles, deleting any vertex shows that it lies in at least
$f(n)-f(n-1)$ of them. We use this bound on the rainbow degree to control the edges
between the parts, and an analogous count for sets of unassigned
vertices to obtain the partition.

As in the work of Balogh et al.~\cite{B}, we start with a properly
coloured $K_4$. An outside vertex can join a part if it has the
required colours to the other three vertices. A flag inequality on six positions gives a $K_4$ for which many
vertices can be assigned to the parts and few crossing edges have
the wrong colour. Following an idea used for the pentagon by
Lidick\'y, Mattes and Pfender~\cite[Section 2]{L}, we apply the
inequality to a blow-up and transfer the information back to the
original graph. Here four copies of each vertex suffice.

For $n\ge80$, the conclusion of this step is particularly simple.
There are four disjoint sets with $N$ vertices in total and at least
\begin{equation}\label{introthreshold}
                    .37N^2+.30N(n-N)
\end{equation}
correctly coloured edges between them. There are at most $3N^2/8$
crossing edges, so at most $N/60$ vertices are unplaced.
Among assignments satisfying this bound, choose one with $N$
maximal. No unassigned vertex can then have sufficiently many edges
of the prescribed colours to be added to a part. Counting the rainbow
triangles through the unassigned vertices gives a contradiction.

Once all vertices have been placed, we choose the partition with
the most correctly coloured crossing edges. Correcting all remaining
crossing edges creates rainbow triangles in three parts and destroys
those meeting just two. We count the latter triangles in two ways.
If correcting the edges does not increase the total, one endpoint of
a wrongly coloured edge must have many neighbours of a particular
colour in its own part. This leaves too few pairs in that part to
supply the rainbow degree required by deletion. The two bounds at this vertex are incompatible. Once all crossing
edges have the prescribed colours, a balancing argument forces
the four parts to have nearly equal sizes, and the induction
hypothesis applies within each part. The orders up to fourteen are
verified directly; the small-order estimates required in the
induction are checked by exact arithmetic as described in
Appendix~\ref{finiteappendix}.

For Theorem~\ref{gap}, we retain an error of order $n$ throughout
the preceding argument. The result is a partition in which the
four part sizes differ from $n/4$ by bounded amounts and only
a bounded number of crossing edges have the wrong colour. The
number of rainbow triangles lost by a single wrong edge is
$n/3+o(n)$, whereas an unbalanced partition loses at least
$3n/8-O(1)$ triangles even if all its crossing edges have the
prescribed colours. A construction with one wrong edge gives
an upper bound of $n/3+O(1)$ on $h(n)$. These estimates force
a maximiser without a balanced proper split to have balanced
part sizes and exactly one wrong edge, for all sufficiently large $n$.

For the error term in $h(n)$, we must maximise the additional
triangles created by that edge minus the deficits within its two
incident parts. The resulting auxiliary problem asks for the maximum
of the number of rainbow triangles plus a prescribed colour degree
at a vertex of a smaller complete graph. For large orders, the maximiser of this
auxiliary problem must itself have a balanced proper split.
Its recurrence leads to the correction term in
Theorem~\ref{gap}. The same structural estimates, with a smaller
error, also yield the uniform lower bound $h(n)>n/80$.

\newpage
\section{Preliminaries}\label{setup}
All graphs are finite and simple. All terminating decimals denote exact
rational numbers, not rounded approximations; for instance, $.394010$ means
$394010/10^6$. The finite verifications use integer or rational arithmetic,
without numerical tolerances. Fix a three-edge-colouring of
$K_n$ on vertex set $V$.
Let $T(X)$ count the rainbow triangles induced by a vertex set $X$ in
this colouring. Write $T=T(V)$.
For $v\notin X$ let $L_v(X)$ count the rainbow triangles containing $v$
and two vertices in $X$. We call $L_v(V\setminus\{v\})$ the rainbow
degree of $v$. Assume throughout the induction step that $n\ge15$
and
\begin{equation}\label{ind}
 T\ge f(n),\qquad T(X)\le f(|X|)\quad(X\subsetneq V).
\end{equation}
The second inequality is the numerical part of the induction
hypothesis; the equality cases will be used only at the end. Every triangle either avoids $v$ or
contains it. Thus for each $v\in V$,
\begin{equation}\label{deletion}
 L_v(V\setminus\{v\})=T-T(V\setminus\{v\})\ge f(n)-f(n-1).
\end{equation}
We write $x_+=\max\{x,0\}$ for the positive part of $x$.

Put $Q(j)=(j^3-j)/15$, $\eta(j)=Q(j)-f(j)$ and $g(j)=f(j+1)-f(j)$.
The polynomial $Q$ satisfies $Q(4q)=4Q(q)+4q^3$.
It agrees with $f$ at powers of four. We record estimates for the rounding error and the increments of $f$.

\begin{lemma}\label{constructionestimates}
We have
\begin{equation}\label{eq:arith}
 \begin{aligned}
 0\le \eta(j)&\le j\ceil{\log_4 j}/5 &&(j\ge1),\\
 g(j)&\ge (j^2-1)/5 &&(j\ge0),\\
 g(j-1)-g(j-2)&\le j/2 &&(j\ge2).
 \end{aligned}
\end{equation}
\end{lemma}
\begin{proof}
Write $j=4q+r$, where $0\le r\le3$. Of the four parts in~\eqref{rec},
$r$ have size $q+1$ and the rest have size $q$. To count triples in
three different parts, start with four sets of size $q$ and add one
vertex to each of $r$ parts. According as a triple contains zero,
one, two or three of the new vertices, we obtain
\[
 \sum_{i<k<l}s_i s_k s_l=4q^3+3rq^2+2\binom r2q+\binom r3 .
\]
For example, if two new vertices are used, the third vertex can be
chosen from the $2q$ old vertices in the other two parts. Substituting
in~\eqref{rec} and using $\sum_i s_i=j$ gives
\begin{align*}
 \eta(j)-\sum_i\eta(s_i)
 &=\frac{j^3-(4-r)q^3-r(q+1)^3}{15}
     -4q^3-3rq^2-2\binom r2q-\binom r3\\
 &=\begin{cases}
 0 & r=0,\\
 3(j-1)/20 & r=1,\\
 j/5 & r=2,\\
 3(j+1)/20 & r=3.
 \end{cases}
\end{align*}
The identity also holds at $j=2$ by direct substitution. In each case
the difference lies between $0$ and $j/5$. Continue the formal
partition down to sets of size at most one. At depth $k$ each set has
size at most $\ceil{j/4^k}$, and the total size at any given depth is
at most $j$. There are at most $\ceil{\log_4 j}$ levels of nontrivial
partitions. Summing the differences proves the first assertion, since
$\eta(0)=\eta(1)=0$.

To pass from $j$ to $j+1$ enlarge a part of size $q$. The gain inside
that part is $g(q)$. A new crossing triangle uses one vertex in each
of two of the other three parts. The sum of the three pairwise products
of their sizes is $3q^2+2qr+\binom r2$. Hence
\begin{equation}\label{increment}
 g(4q+r)=g(q)+3q^2+2qr+\binom r2 .
\end{equation}
This holds also for $j=0,1,2$ by inspection. Consequently
\[
 [5g(j)-j^2]-[5g(q)-q^2]=2qr+\frac{r(3r-5)}2 .
\]
The right side is nonnegative for $j\ge2$. At $j=0,1$ the quantity
$5g(j)-j^2$ is $0,-1$, respectively, so the second assertion follows
by induction.

For the third assertion apply~\eqref{increment} to $j-1$ and $j-2$.
We obtain
\[
 g(j-1)-g(j-2)=
 \begin{cases}
 2q & r=0,\\
 g(q)-g(q-1) & r=1,\\
 2q & r=2,\\
 2q+1 & r=3.
 \end{cases}
\]
Only $r=1$ requires induction. In this case $q\ge1$ and
$g(4q-1)=g(q-1)+3q^2$, so the difference reduces to that at $q+1$.
It is at most $(q+1)/2\le j/2$, as required.
\end{proof}

Identify the colours with the three nonzero elements of the group
$\F$, whose elements we denote by $0,1,2,3$. We use $1,2,3$ for red, blue and green, respectively. Thus $1+2=3$ and
$i+i=0$ for all $i$. Three colours are distinct
if and only if their sum is zero. Assign labels from $\F$ to the vertices
of a set $A\subseteq V$ of size $N>0$. Write $V_i$ for the class of
label $i$, $s_i=|V_i|$, $s=(s_0,s_1,s_2,s_3)$ and $m=n-N$. We allow empty classes at this stage.
A pair between distinct classes
$i,j$ is \emph{correct} if it has colour $i+j$, and \emph{wrong} otherwise.
Let $E$ and $e$ denote the respective numbers of these pairs. Put
\begin{equation}\label{H}
 H=e+\frac12\sum_i(s_i-N/4)^2=\frac38N^2-E.
\end{equation}
Indeed, expanding the squares gives
\[
 E+e=\sum_{i<j}s_i s_j=\frac12\Big(N^2-\sum_i s_i^2\Big)
      =\frac38N^2-\frac12\sum_i(s_i-N/4)^2 .
\]
Thus a lower bound on $E$ controls both the number of wrong edges and
the sizes of the parts.
We call the assignment full if $N=n$.
Correcting the assignment means recolouring all wrong pairs as prescribed,
without changing any other pair. The resulting number of rainbow triangles
in $A$ is
\begin{equation}\label{template}
 \Tz=\sum_i T(V_i)+\sum_{i<j<k}s_i s_j s_k
     =P(s)-\sum_i D_i,\quad
 D_i=f(s_i)-T(V_i),
\end{equation}
where $P(s)=\sum_i f(s_i)+\sum_{i<j<k}s_is_js_k$.

\begin{lemma}\label{balance}
Assume $T(X)\le f(|X|)$ for every proper subset $X$ of $V$. If $H\le .015N^2$, then $N/10\le s_i\le2N/5$ for every $i$,
and $\Tz\le P(s)\le f(N)$. Equality in both triangle-count inequalities
holds precisely for
balanced sizes and $T(V_i)=f(s_i)$ for all $i$.
\end{lemma}
\begin{proof}
Write $b_i=s_i-N/4$. Since $\sum_i b_i=0$, Cauchy's inequality gives
$b_i^2=(\sum_{j\ne i}b_j)^2\le3\sum_{j\ne i}b_j^2$. Hence
\[
 b_i^2\le\frac34\sum_j b_j^2\le\frac32H\le.0225N^2 .
\]
Hence all four classes satisfy the size bounds and are nonempty
proper subsets of $V$, so $D_i\ge0$ for all $i$. By~\eqref{template}, equality
in $\Tz\le P(s)$ holds precisely when all four deficits vanish.

Let $a$ be a largest size and $b$ a smallest size, and suppose
$a\ge b+2$. Write $c,d$ for the other two sizes. Replace $(a,b)$ by
$(a-1,b+1)$. Of the two terms in the expression for the crossing count
\[
                    ab(c+d)+(a+b)cd
\]
only the first changes. It increases by $(a-b-1)(c+d)$. The change
in the sum of the internal bounds is $-g(a-1)+g(b)$.
By Lemma~\ref{constructionestimates},
\[
 g(a-1)-g(b)=\sum_{j=b+2}^{a}\big(g(j-1)-g(j-2)\big)
            \le(a-b-1)a/2 .
\]
Thus the increase in $P$ is at least
\begin{equation}\label{move}
 (a-b-1)(N-3a/2-b)\ge .15N(a-b-1)>0 ,
\end{equation}
since $a\le2N/5$ and $b\le N/4$. The largest size cannot increase
under such a move. We may therefore repeat the argument as long as two
sizes differ by at least two. Each move decreases $\sum_i s_i^2$ by
$2(a-b-1)$, so the process terminates. The balanced vector has value
$f(N)$ by~\eqref{rec}. Strict increase proves the equality statement.
\end{proof}

Under~\eqref{ind}, a full assignment with $H\le .015n^2$ has
$\Tz\le f(n)\le T$. Thus correction of the wrong edges cannot increase the number of
rainbow triangles. Together with~\eqref{deletion}, this will exclude
wrong edges in a full assignment maximising $E$.

\section{An approximate extremal structure}\label{sec:flags}
\subsection{Choosing the initial parts}
We begin with a properly coloured four-set $R$. Give one vertex
label $0$ and each of the other three vertices the colour of its edge
to the first. Opposite edges of $R$ have the same colour, so every
edge of $R$ has colour equal to the sum of its labels.

For $x\in R$, put
\[
 A_x=\{x\}\cup\{y\in V\setminus R:
             c(yu)=c(xu)\text{ for all }u\in R\setminus\{x\}\},
\]
where $c$ denotes the colouring. We say that a vertex in $A_x$ has
the \emph{role} of $x$. The edge $xy$ is unrestricted. The sets $A_x$
are disjoint, since two vertices of $R$ have different colours to any
third vertex of $R$. Give each vertex of $A_x$ the label of $x$,
leaving the other vertices unassigned. All crossing edges incident
with $R$ are then correct. A wrong edge can only join two vertices
outside $R$.

The choice of $R$ matters even in the construction defining $f(n)$.
For instance, at order $16$ a transversal of the four parts gives
$N=16$ and $E=96$. If $R$ consists of the vertices in a single part,
each outside vertex sees $R$ in one colour. We then have $N=4$
and $E=6$. Neither assignment has a wrong edge.

The four vertices of $R$ determine the parts. Two further vertices
suffice to test whether an edge between the parts is correct.
On a finite set let a
symmetric function on pairs, including equal pairs, take values in the
three colours. Draw six points independently and uniformly, with
replacement, and colour the pairs of the six positions by this function.
Write $\rho$ for the probability that the first three positions form a
rainbow triangle. Let $\mathcal R$ be the event that the first four
positions form a properly coloured $K_4$. We call the ordered
quadruple of the first four points the root. If two sampled points
coincide, the corresponding positions have the same colour to every
third position. Thus the three points of a rainbow triangle are
distinct, as are the four points of any proper root.

On $\mathcal R$ fix the actual values of the four root points.
Index their roles by the positions $0,1,2,3$ in the root. Write $p_i$
for the conditional probability that the fifth point has role $i$.
The roles are disjoint, so $z=\sum_i p_i$ is the probability of
having a role. Let $\omega$ be the
conditional probability that the last two points have distinct roles
and the colour between them differs from that between the corresponding
roots. Define
\begin{equation}\label{J}
 J=\omega+\sum_i(p_i-z/4)^2+.25z(1-z)-.0285z^2
\end{equation}
on $\mathcal R$, and put $J=z=0$ otherwise.

\begin{lemma}\label{flaglem}
For the sampling scheme above,
\[
         \rho+2.44\,\EE J<.394010 .
\]
\end{lemma}

The first two terms in~\eqref{J} measure the frequency of wrong edges
and the imbalance of the parts. For a proper root their sum is $2H$
divided by the square of the order of the graph. The third term is
one eighth of the probability that exactly one of the two new points
has a role. The final term favours larger assignments.
Appendix~\ref{checks} proves Lemma~\ref{flaglem} by an exact
sum-of-squares calculation.

For $\rho>.394010$, Lemma~\ref{flaglem} gives a root with $J<0$.
A stronger estimate follows from
\begin{equation}\label{square}
       4\EE[\mathbf1_{\mathcal R}(2-z)]\le \rho .
\end{equation}
Fix the first three points. Let $I$ be the indicator that they form
a rainbow triangle, and let $d$ be the conditional probability that an
independent fourth point completes them to a proper root. Then
$dI=d$, $\EE I=\rho$ and $\EE d=\Pr(\mathcal R)$.

When $I=1$, the colour from each of the three points to any completion
is forced. It is the colour missing at that point in the triangle.
These three missing colours are distinct. Hence, once the fourth
point completes the triangle, a fifth point has role $3$ if and only
if it too is a completion of the first three. Conditional on the first
three points, the two completion events are independent and both have
probability $d$. Taking $p_i=0$ off $\mathcal R$, we obtain
\[
 \EE[\mathbf1_{\mathcal R}p_3\mid\text{first three points}]=d^2 .
\]
Permuting the four root positions preserves their joint distribution,
so the four expectations $\EE[\mathbf1_{\mathcal R}p_i]$ are equal.
This gives $\EE[\mathbf1_{\mathcal R}z]=4\EE d^2$. We conclude that
\begin{align*}
 \rho-4\EE[\mathbf1_{\mathcal R}(2-z)]
   &=\EE I-8\EE d+16\EE d^2\\
   &=\EE(I-4d)^2\ge0,
\end{align*}
where the last equality uses $I^2=I$ and $Id=d$.

For three points in distinct parts of a proper split with equal parts,
every point in the fourth part completes the triangle. A point in
an occupied part cannot complete it, since an outside vertex of
the triangle sees it and the vertex of that part in the same colour.
Thus $d=1/4$ and $I=4d=1$.

Suppose we know a lower bound $\rho\ge r>.394010$. For any $q\ge0$,
Lemma~\ref{flaglem} and~\eqref{square} give
\[
 \EE\big[J+q\mathbf1_{\mathcal R}(2-z)\big]
 < \frac{.394010-\rho}{2.44}+\frac{q\rho}{4}.
\]
Take $q=4(1-.394010/r)/2.44$. The right side is then zero at
$\rho=r$ and decreases with $\rho$.
To allow for the loss of $n/80$ triangles in Section~\ref{stability},
we shall use the following values of $r$ and $q$.
\begin{equation}\label{density}
 r_n=\frac{6f(n)}{n^3}+\frac1{n^2}
   \begin{cases}3/8 & n<80,\\ 3/10 & n\ge80,\end{cases}
 \qquad q_n=\frac4{2.44}\bigg(1-\frac{.394010}{r_n}\bigg).
\end{equation}
Keeping $n$ fixed and writing $m=n-N$, define
\begin{equation}\label{good}
 \Phi(N)=
 \begin{cases}
  .37N^2+.30Nm & n\ge80\text{ or }N=n\ge56,\\
  1+\floor{.36075N^2+Nm/8+q_n n(N+2m)/2} & \text{otherwise}.
 \end{cases}
\end{equation}
The first expression is~\eqref{introthreshold}; the second retains
the sharper finite-order bound. The coefficient $.30$ gives the same
term in $Nm$ in the upper and lower estimates in Subsection~\ref{extend}.

\begin{lemma}\label{partial}
If $n\ge15$ and $T\ge f(n)-n/80$, there exists an assignment with
$E\ge\Phi(N)$. The same holds for $T\ge f(n)-Cn$ for each fixed
$C>0$ and all sufficiently large $n$.
\end{lemma}
\begin{proof}

Replace each vertex
of $K_n$ by a fibre of four points inducing a properly coloured $K_4$,
keeping the original colours between fibres. Give all diagonal pairs
a fixed colour. A rainbow triangle cannot use exactly two fibres,
since the point in the fibre represented once would see both other
points in the same colour. Each of the $T$ rainbow triangles on three
fibres gives $6\cdot4^3$ ordered samples. Each single fibre gives
$4\cdot3\cdot2=24$ ordered samples. Consequently
\[
 \rho=\frac{6\cdot4^3T+24n}{(4n)^3}
      =\frac{6T}{n^3}+\frac{3}{8n^2}.
\]
If $n<80$, the integer $f(n)-T$ is at most $n/80<1$, so $T\ge f(n)$.
If $n\ge80$, the possible loss in the first term is at most $6/(80n^2)$.
Since $3/8-6/80=3/10$, both cases give $\rho\ge r_n$.

The numerical estimates we need are
\begin{equation}\label{scalarcheck}
 \begin{aligned}
 r_n&>.394010 &&(15\le n\le127),\\
 q_n&>.0185 &&(56\le n\le127),\\
 q_n&>.0224,\quad n(.0285-q_n)<2(.2785+2q_n) &&(80\le n\le127).
 \end{aligned}
\end{equation}
For these finite comparisons see Appendix~\ref{params}.
For $n\ge128$ we have
\[
 .4-r_n=\frac{6\eta(n)}{n^3}+\frac{.1}{n^2}
 \le\frac{1.2\ceil{\log_4 n}+.1}{n^2}<.0003
\]
by~\eqref{eq:arith}. Use $4.9/128^2$ through order $256$,
and $(1.2(j+1)+.1)/16^j$ for $4^j<n\le4^{j+1}$, $j\ge4$.
For the assertion with fixed $C$, replace $r_n$ by
$6(f(n)-Cn)/n^3+3/(8n^2)$ in~\eqref{density}. This tends to $.4$
and thus also exceeds $.3997$ for all sufficiently large $n$.
In this case $\Phi(N)$ is unchanged.

In both cases $q_n>0$. With the preceding choice of $q$ we have
\[
 \EE\big[J+q_n\mathbf1_{\mathcal R}(2-z)\big]
 <\frac{.394010-\rho}{2.44}+\frac{q_n\rho}{4}
 =\frac{.394010}{2.44}\bigg(1-\frac{\rho}{r_n}\bigg)\le0.
\]
The random variable on the left vanishes outside $\mathcal R$.
Hence there is a proper root with $J+q_n(2-z)<0$. Fix such a root.
No two root points coincide. If two are in the same fibre, then all
four are, since an outside point sees those two in the same colour.
In that case no outside point has a role, so $z\le1/n$ and
$J\ge z(.25-.2785z)\ge0$, a contradiction.
Thus the four root fibres are distinct. Give one root label $0$ and
each other root the colour of its edge to the first. Every root pair
then has colour the sum of its labels.

Every point in a root fibre has the role of its root, since the colour to
that root is unrestricted. In any other fibre either all points have
the same role or none has a role. Assign the original vertices with roles
the corresponding labels. Each vertex has the same number of copies,
so $p_i=s_i/n$ and $z=N/n$. A wrong pair of original vertices gives
two orders for the last two positions, each of probability $1/n^2$.
Thus $\omega=2e/n^2$. Substitution in~\eqref{J} gives
\[
 n^2J=2e+\sum_i(s_i-N/4)^2+.25Nm-.0285N^2
     =2H+.25Nm-.0285N^2.
\]
Since $n^2(2-z)=n(2n-N)=n(N+2m)$, our choice of the root gives
\begin{equation}\label{raw}
        2H+.25Nm+q_n n(N+2m)<.0285N^2.
\end{equation}

Substituting $2H=.75N^2-2E$ in~\eqref{raw} yields
\[
 E>.36075N^2+Nm/8+q_n n(N+2m)/2 .
\]
Since $E$ is integral, the strict inequality gives the second line of
\eqref{good}.

By~\eqref{H}, the first line of~\eqref{good} is equivalent to
$2H+.60Nm\le .01N^2$. Since $n(N+2m)=N^2+3Nm+2m^2$, we have
\[
 2H+(.25+3q_n)Nm<(.0285-q_n)N^2.
\]
If $N=n\ge56$, it suffices that $q_n>.0185$, which follows from
\eqref{scalarcheck} or the bound for $n\ge128$ below.
If $m>0$ and $80\le n\le127$, drop $2H$, divide by $N$ and replace
$N$ on the right by $n-m$. This gives
\[
              (.2785+2q_n)m<(.0285-q_n)n .
\]
By~\eqref{scalarcheck}, $m<2$, so $m=1$ and $N\ge79$. Moving the
term $(q_n-.0185)N^2$ to the left now gives
\[
 2H+\big[.25+3q_n+(q_n-.0185)N\big]N<.01N^2 .
\]
The coefficient in brackets exceeds $.3172+.0039\cdot79>.60$.
Finally, for $n\ge128$ we have $r_n>.3997$ and hence $q_n>.0233$,
taking $n$ sufficiently large in the fixed-$C$ case. Thus
\[
 2H+.60Nm\le\frac{.60}{.3199}(2H+.3199Nm)
           <\frac{.60}{.3199}\cdot.0052N^2<.01N^2 .
\]
The lemma follows.
\end{proof}

From now on we retain only the lower bound on $E$. The four sets
need no longer be the role classes of any root. Among all assignments
with $E\ge\Phi(N)$ choose one with $N$ largest, and subject to this
choose one with $E$ largest. The first maximality condition is used when adding a vertex;
the second is used when changing its label. Since both
lines of~\eqref{good} give $\Phi(N)\ge .36N^2$, we have
$H\le .015N^2$. Under~\eqref{ind}, Lemma~\ref{balance} therefore
applies.

\subsection{Extending the partition}\label{extend}

\begin{lemma}\label{fullassignment}
Assume~\eqref{ind} and $n\ge15$. The assignment chosen in
Section~\ref{sec:flags} is full.
\end{lemma}

We count rainbow triangles containing exactly one unassigned vertex.
For the upper bound we consider the correct edges gained by assigning
each of the four possible labels.

Let $v\in V$. We group its neighbours in $A$ according to their labels
and the colours of their edges to $v$. Write
$a_{ij}$ for the number of such neighbours with label $i$ joined to $v$
in colour $i+j$. Equivalently, a neighbour $x$ of label $i$ lies in
column $j=i+c(vx)$. This is the unique label for $v$ that would make
$vx$ correct. The matrix has zero diagonal, since zero is not a colour.
Write $r_i$ for its row sums and $C_j$ for its column sums. If
$v\notin A$, then $r_i=s_i$ and assigning label $j$ to $v$ adds $C_j$
correct pairs. If $v\in A$ has label $0$, then $r_0=s_0-1$ and
$r_i=s_i$ for $i\ne0$. Changing the label of $v$ to $j$ changes $E$
by exactly $C_j-C_0$, since all pairs avoiding $v$ are unaffected.

A pair in a row can make a rainbow triangle with $v$ only if the two
columns differ. Write $\ell_i$ for the number of pairs in row $i$ in
different columns which fail to do so. A correct pair in distinct rows
makes a rainbow triangle with $v$ precisely when the columns agree.
Indeed, for cells $(i,j)$ and $(k,l)$ the sum of the three colours is
$(i+j)+(k+l)+(i+k)=j+l$. This vanishes if and only if $j=l$.
For instance, between rows $1$ and $2$ the prescribed colour is $3$.
To complete a rainbow triangle, the colours at $v$ must be $1,2$ in
some order. These are exactly the pairs in column $0$ or column $3$
of those two rows.

We first count all pairs in a common row or a common column, excluding
pairs in the same cell. The two counts are disjoint, since the intersection of a row and
a column is a single cell. Their sum is
\[
 \sum_i\binom{r_i}{2}+\sum_j\binom{C_j}{2}
                 -2\sum_{i,j}\binom{a_{ij}}2 .
\]
The linear terms cancel, since the row sums and the column sums have
the same total. Thus, putting
\begin{equation}\label{W}
 W=\tfrac12\sum_i r_i^2+\tfrac12\sum_j C_j^2-\sum_{i,j}a_{ij}^2,
\end{equation}
we have
\begin{equation}\label{link}
 L_v(A\setminus\{v\})\le W+e-w-\sum_i\ell_i ,
\end{equation}
where $w$ is the number of wrong pairs at $v$, taken as $0$ if $v\notin A$.
Indeed we must discard the $\ell_i$ failed pairs in each row. Among
pairs in distinct rows, every correct pair that contributes has
already been counted in a column. The only possible omissions are
wrong pairs with neither endpoint $v$. There are $e-w$ such pairs.
Adding them all gives an upper bound, since some may already occur
in the column count.

At most three entries in each column are nonzero. Cauchy's inequality
gives $C_j^2\le3\sum_i a_{ij}^2$ for each $j$. Substitution in
\eqref{W} yields
\begin{equation}\label{easyW}
 W\le\tfrac12\sum_{i=0}^3 r_i^2+\tfrac16\sum_{j=0}^3 C_j^2 .
\end{equation}

\begin{proof}[Proof of Lemma~\ref{fullassignment}]
Suppose $m>0$. For an unassigned vertex $v$, all four rows and all
four columns enter the sums. We have $r_i=s_i$ and
\begin{equation}\label{cap}
     C_j\le\ceil{\Phi(N+1)}-1-E \quad(0\le j\le3),
\end{equation}
since maximality of $N$ implies $E+C_j<\Phi(N+1)$ and the left side
is integral. This gives four simultaneous upper bounds for the column
sums at every unassigned vertex.

For a lower bound, count the rainbow triangles having exactly one vertex
outside $A$. There are $T(A)$ rainbow triangles wholly inside
$A$, at most $N\binom m2$ with two vertices outside, and at most
$f(m)$ wholly outside by~\eqref{ind}. The triangles left over are
counted once each in $\sum_{v\notin A}L_v(A)$. Thus
\begin{equation}\label{avg}
 \sum_{v\notin A}L_v(A)
 \ge f(n)-T(A)-N\binom m2-f(m).
\end{equation}

For $15\le n\le79$ choose $v$ maximising $L_v(A)$ among the $m$
unassigned vertices. Its value is at least the right side
of~\eqref{avg} divided by $m$. Appendix~\ref{params} retains the
integer constraints on the matrix at this vertex and shows that
the lower bound is incompatible with~\eqref{cap} and~\eqref{link}
together with the correction estimate of Subsection~\ref{correct}.

Suppose now that $n\ge80$.
Here $2H+.60Nm\le.01N^2$ by~\eqref{good}, so $m\le N/60$. As
$\Phi(N)=.07N^2+.30nN$, we obtain
\[
 C_j<\Phi(N+1)-\Phi(N)=.44N+.30m+.07
 \le .44N+.37m<.45N .
\]
Here $.07\le .07m$ since $m\ge1$. The four numbers $C_j/N$ sum
to one and are at most $.45$. If $0<x\le y<.45$ are two of them,
moving $t=\min\{x,.45-y\}$ from $x$ to $y$ increases the sum of
their squares by $2t(y-x)+2t^2$. Repeating this operation leaves
$.45,.45,.10,0$ in some order. Hence
\[
               \sum_j C_j^2\le (2\cdot.45^2+.10^2)N^2 .
\]
Using $w=0$, $r_i=s_i$ and $e+\tfrac12\sum_i s_i^2=H+N^2/8$
in~\eqref{link} and~\eqref{easyW}, we obtain
\begin{align*}
 L_v(A)&\le H+N^2/8+\tfrac16\sum_j C_j^2\\
       &\le\big(.005+1/8+(2\cdot.45^2+.10^2)/6\big)N^2-.30Nm\\
       &=\tfrac{239}{1200}N^2-.30Nm.
\end{align*}

On the other hand $T(A)\le f(N)$ by~\eqref{ind}. To estimate the
difference $f(n)-f(N)$ in~\eqref{avg}, sum~\eqref{eq:arith} over
the $m$ successive increments. This gives
\begin{align*}
 \frac{f(n)-f(N)}m
  &=\frac1m\sum_{j=0}^{m-1}g(N+j)
    \ge\frac1{5m}\sum_{j=0}^{m-1}\big((N+j)^2-1\big)\\
  &=\frac{N^2}5+\frac{N(m-1)}5+\frac{(m-1)(2m-1)}{30}-\frac15 .
\end{align*}
Since $f(m)/m\le(m^2-1)/15$, it follows that
\begin{align*}
 \frac1m\sum_{v\notin A}L_v(A)
 &\ge\frac{f(n)-f(N)}m-\frac{N(m-1)}2-\frac{m^2-1}{15}\\
 &\ge\frac{N^2}5-.30Nm+\frac{3N-m-1}{10}.
\end{align*}
The lower bound on the average exceeds the upper bound at each
vertex by $N^2/1200+(3N-m-1)/10>0$, since $1\le m\le N/60$.
This contradiction proves that $m=0$.
\end{proof}

\section{From approximate to exact structure}\label{exact}
\subsection{Correcting the crossing edges}\label{correct}

Suppose first that the parts all have size $M$ and that only one
edge $xy$ is wrong. Say $x\in V_0$, $y\in V_1$, and $xy$ is blue
when it should be red. Correcting $xy$ creates $2M$ rainbow triangles,
one for each vertex of $V_2\cup V_3$. The only rainbow triangles lost
are those containing a green edge from $x$ within $V_0$ or from $y$
within $V_1$. There are at most $2(M-1)$ such triangles. In particular,
even if both endpoints have all their internal edges green, the
correction gives a net gain.

For several wrong edges two difficulties arise. Counting gains separately
for each edge may count a triangle twice, and unequal part sizes
may reduce the gain even for a single edge. We count the net change directly,
keeping track of the colour required of the internal edge in the
example above. The count also applies to partial assignments, as
will be needed in Appendix~\ref{params}.

Now let $v\in A$. Add its label to all the labels, so that $v$ has
label $0$. As each sum of two labels is unchanged, this translation
preserves the correct and wrong edges. With $a=s_0$ the matrix of
Subsection~\ref{extend} at $v$ has the form
\begin{equation}\label{matrix}
 \begin{pmatrix}
 0&q_1&q_2&q_3\\
 t_1&0&y_1&z_1\\
 t_2&z_2&0&y_2\\
 t_3&y_3&z_3&0
 \end{pmatrix}.
\end{equation}
Row $0$ records the three colours within the part of $v$, and
column $0$ records its correct edges to the other parts. The remaining
six off-diagonal entries record the wrong edges incident with $v$.
For an edge with endpoints in $A$ define its \emph{deviation} to be
its colour plus the sum of its endpoint labels in $\F$. Thus the column
of a neighbour in~\eqref{matrix} is the deviation of its edge to $v$.
In the example above the deviation of $xy$ is green.

For a vertex in $A$, local sums in this translated matrix run over
rows $1,2,3$ or columns $1,2,3$ unless indicated otherwise.
Put $x_i=y_i+z_i=s_i-t_i$, so $w=\sum_i x_i$. Write $u_j$ and
$\Delta_j$ for the sum and difference, respectively, of the two
off-diagonal entries outside row $0$ in column $j$. Set
\[
\begin{aligned}
 q&=(q_1,q_2,q_3), & u&=(z_2+y_3,z_3+y_1,z_1+y_2),\\
 X&=\sum_i x_i^2,  & \Delta&=(z_2-y_3,z_3-y_1,z_1-y_2),\\
 S&=\sum_i y_i z_i. &&
\end{aligned}
\]
Thus $u_j$ counts the wrong edges of deviation $j$ at $v$,
$\sum_j u_j=w$ and $\sum_j q_j=a-1$. We use Euclidean norms.
Counting the squares of the six entries $y_i,z_i$ by rows gives
$\sum_i(y_i^2+z_i^2)=X-2S$. Counting them by columns gives
$\tfrac12(\norm u^2+\norm\Delta^2)$, since
$(y+z)^2+(y-z)^2=2(y^2+z^2)$. Hence
\begin{equation}\label{identity}
 X=\tfrac12(\norm{u}^2+\norm{\Delta}^2)+2S .
\end{equation}
In any sum over $v$ we translate the labels afresh at each vertex.
In particular, $a$ always denotes the size of the part containing
the summation vertex.

Counting at opposite ends of wrong edges gives
\begin{equation}\label{reverse}
 \sum_{v\in A}\sum_i s_i x_i=\sum_{v\in A}aw,
\end{equation}
since a wrong edge between classes of sizes $b,c$ contributes $c$
at its first end and $b$ at its second end on the left, and $b,c$
in the reverse order on the right. The identity holds for the sum over $v$, not necessarily at an
individual vertex.

\begin{lemma}[Correction lemma]\label{corr}
For $0\le\theta\le1$ we have the following bound, where the inner
sums at each $v$ run over $i=1,2,3$ in its translated matrix.
\begin{equation}\label{correction}
\begin{aligned}
 T(A)-\Tz\le\sum_{v\in A}\Big[&
 \tfrac12(w^2-\norm{\Delta}^2)-(N/2-a)w\\
 &+\theta\big(\textstyle\sum_i s_i x_i-X-\sum_i\ell_i\big)
 +(1-\theta)q\cdot u\Big].
\end{aligned}
\end{equation}
\end{lemma}
\begin{proof}
Triples within one class are unaffected. Write $L$ for the number
of rainbow triangles meeting just two classes before correction,
and $G$ for the number of nonrainbow triples meeting three classes
before correction. Every triple of the first kind ceases to be
rainbow, and every triple of the second kind becomes rainbow. Thus
\[
                         T(A)-\Tz=L-G .
\]
We count $-G$ first and then give two bounds for $L$.

Consider first the triangles meeting three distinct classes. The sum of the deviations on a triangle is the sum of its colours,
since each vertex label occurs twice. Thus a triangle is rainbow
precisely when the sum of its deviations is zero.

Let $U$ be a triple in three distinct classes. Let $k$ be its number
of wrong edges and $h$ the number of unordered pairs of its wrong
edges having equal deviation. Its contribution to $-G$ is at most
\[
                            -k+\binom k2+h .
\]
For $k=0$ both quantities vanish. If $k=1$, the single nonzero
deviation prevents $U$ from being rainbow and both quantities are
$-1$. If $k=2$, the two nonzero deviations sum to zero exactly when
they agree, and the contribution is $-1+h$. If $k=3$, the proposed
bound is $h\ge0$, whereas the contribution is either $0$ or $-1$.

A wrong edge between classes of orders $a,b$ occurs in $N-a-b$
triples of this kind. Split its contribution to the linear term as
\[
                    -(N-a-b)=-(N/2-a)-(N/2-b).
\]
Summing over the edges gives $-\sum_{v\in A}(N/2-a)w$.
To sum $\binom k2$ and $h$, count each pair of wrong edges at its
unique common endpoint $v$. The other endpoints must be in distinct
outside rows. Thus $\binom k2$ gives $\sum_{i<j}x_i x_j=(w^2-X)/2$
at $v$. For $h$ the two entries must also be in the same column.
For instance, column $1$ gives $z_2y_3=(u_1^2-\Delta_1^2)/4$ pairs.
Summing over the three columns and applying~\eqref{identity} gives
\[
 \frac{w^2-X}{2}+\frac{\norm u^2-\norm\Delta^2}{4}
           =\frac{w^2-\norm\Delta^2}{2}-S .
\]
Consequently
\begin{equation}\label{gainthree}
 -G\le\sum_{v\in A}\bigg[\frac{w^2-\norm\Delta^2}{2}
                      -(N/2-a)w-S\bigg].
\end{equation}

Consider the triangles meeting two classes. Each triangle counted by $L$ has a unique vertex $v$ in the class
represented once. Its other vertices are in one outside row $i$.
They must lie in different cells, as their edges to $v$ have different
colours. The three cell sizes are $t_i,y_i,z_i$, so there are
\[
 t_iy_i+t_iz_i+y_iz_i=(s_i-x_i)x_i+y_iz_i
\]
candidate pairs. Exactly $\ell_i$ of these fail to give a rainbow
triangle. Summing first over the rows and then over $v$ gives
\begin{equation}\label{losslone}
 L=\sum_{v\in A}\bigg[\sum_i s_i x_i-X+S-\sum_i\ell_i\bigg].
\end{equation}

For a second bound on those triangles, count their wrong crossing edges. The two crossing edges cannot both be correct, since they would
then have the same colour. Suppose first that just one is wrong.
Let $v$ be its endpoint in the class represented twice, let $x$ be
the other vertex in that class and let $y$ be the remaining vertex.
Thus $vy$ is wrong and $xy$ is correct. If $vy$ has deviation $j$,
then the deviation of $vx$ must also be $j$, since the deviation
of $xy$ is zero. As $vx$ is an internal edge, its deviation is its
colour. For each $j$ there are $u_j$ choices for $y$ and $q_j$
choices for $x$. These choices need not make $xy$ correct. Dropping
this requirement gives the upper bound $\sum_j q_j u_j$ at $v$.

If both crossing edges are wrong, count instead at their common
endpoint $v$. Their other endpoints occupy the two wrong cells of
a single row $i$, as the two colours at $v$ must differ. This gives
at most $y_i z_i$ choices in row $i$. Together the two cases give
\begin{equation}\label{losspair}
                  L\le\sum_{v\in A}(q\cdot u+S).
\end{equation}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,line cap=round]
\foreach \h in {0,6.5}{
 \begin{scope}[shift={(\h,0)}]
 \coordinate (p) at (0,0);
 \coordinate (q) at (2.8,0);
 \coordinate (r) at (1.4,1.75);
 \filldraw[draw=black!45,fill=black!3,rounded corners=8pt] (-.51,-.43) rectangle (3.31,.43);
 \node[anchor=east] at (-.58,0) {\small $V_0$};
 \node[anchor=west] at (1.86,1.75) {\small $V_1$};
 \draw[blueedge,line width=1.4pt,dashed] (p)--(r);
 \ifdim\h pt=0pt
  \draw[rededge,line width=1.25pt] (q)--(r);
  \draw[greenedge,line width=1.45pt,dash pattern=on .35pt off 2.5pt] (p)--(q);
  \foreach \pt/\lab in {p/v,q/x,r/y}{
   \node[draw,circle,inner sep=0pt,minimum size=16pt,fill=white] at (\pt) {\small $\lab$};}
  \node at (1.4,-.87) {\small One wrong edge};
 \else
  \draw[greenedge,line width=1.45pt,dash pattern=on .35pt off 2.5pt] (q)--(r);
  \draw[rededge,line width=1.25pt] (p)--(q);
  \foreach \pt/\lab in {p/x,q/y,r/v}{
   \node[draw,circle,inner sep=0pt,minimum size=16pt,fill=white] at (\pt) {\small $\lab$};}
  \node at (1.4,-.87) {\small Two wrong edges};
 \fi
 \end{scope}}
\end{tikzpicture}
\caption{The two cases in~\eqref{losspair}, with part labels shown
before translation at $v$. Both crossing edges are prescribed red (solid). On the left the blue edge (dashed) has
green deviation, forcing a green internal edge (dotted). On the
right the crossing edges have different nonzero deviations.}
\label{fig:two}
\end{figure}

Figure~\ref{fig:two} illustrates the two cases. The counts
in~\eqref{losslone} and~\eqref{losspair} need not assign a given
triangle to the same vertex.
We therefore combine them only after summing over all vertices.
Multiply~\eqref{losslone} by $\theta$ and~\eqref{losspair} by
$1-\theta$, and add the results to~\eqref{gainthree}. The coefficient
of $S$ is $-1+\theta+(1-\theta)=0$. The remaining terms give
\eqref{correction}.
\end{proof}

The quantities $\ell_i$ also give upper bounds on the numbers of
rainbow triangles within the classes.
Suppose that row $i$ consists of an entire class $V_i$ of size $s$,
with off-diagonal entries $t,y,z$. Separate its internal rainbow
triangles according to the number of cells that they meet. Those in
one cell number at most $f(t)+f(y)+f(z)$ by~\eqref{ind}, and there
are at most $tyz$ meeting all three cells.

For a triangle meeting just two cells, let $x,x'$ be in the same
cell and let $y'$ be in the other cell. The two colours $c(vx)=c(vx')$
and $c(vy')$ are distinct. If neither $xy'$ nor $x'y'$ were counted
by $\ell_i$, both edges would have the unique third colour. Then
$xx'y'$ could not be rainbow. Hence every such rainbow triangle uses
at least one failed pair. For each failed pair there are at most $s-2$
choices of the third vertex, and we may use the weaker bound $s$.
Consequently
\begin{equation}\label{failed}
 T(V_i)\le f(t)+f(y)+f(z)+tyz+s\ell_i .
\end{equation}

We use~\eqref{failed} and~\eqref{link} together to account for
both the rainbow degree of $v$ and the deficits inside the classes.

\subsection{Excluding wrong edges}\label{big}

By Lemma~\ref{fullassignment}, we may take a full assignment.

\begin{lemma}\label{smalllemma}
Assume~\eqref{ind}, and let $15\le n\le55$. If a full assignment has
$E\ge\Phi(n)$, then it has no wrong edge.
\end{lemma}
\begin{proof}
The proof is the exact finite verification in Appendix~\ref{smallfull}.
\end{proof}

For larger orders we shall need only the lower bound $.37n^2$ on the
number of correct edges.

\begin{lemma}\label{large}
Let $n\ge56$ and assume~\eqref{ind}. If a full assignment has at
least $.37n^2$ correct edges, then every full assignment maximising
the number of correct edges has no wrong edge.
\end{lemma}

Consider first a proper split with four parts of size $M=n/4$.
A vertex $v$ lies in precisely $3M^2$ rainbow triangles meeting three
parts, since we can choose the other two parts in three ways. It lies
in none meeting exactly two parts. The deletion bound is about
$3.2M^2$, so the part containing $v$ must supply about $.2M^2$
rainbow triangles through $v$.

Now allow wrong edges. As the example in Subsection~\ref{correct}
illustrates, a wrong edge at $v$ can account for many rainbow triangles
meeting two parts if the internal edges at $v$ favour a particular
colour. But this reduces the number of pairs in the part of $v$ that
can form a rainbow triangle with $v$. The proof below uses the global
effect of correction to select a vertex at which to compare these two
requirements.

\begin{proof}
Fix any full assignment maximising $E$. Thus $E\ge .37n^2$. Suppose
to the contrary that $e>0$.

Put $M=n/4$ and $t=1/M=4/n\le 1/14$. Throughout this proof we measure
part sizes in units of $M$, so that
\[
 s_i=|V_i|/M=1+d_i,\qquad
 \sum_{i=0}^3 d_i=0,\qquad R^2=\sum_{i=0}^3d_i^2,\qquad K=e/M^2.
\]
We keep $E,e,T$ and $\Tz$ as actual counts. In the local matrix
\eqref{matrix} we divide each entry by $M$, and likewise all row and
column sums, $x_i,w,u_j$ and $\Delta_j$. Consequently $X,S$ and $W$
are measured in units of $M^2$, as are the numbers $\ell_i$ of
failed pairs. For example, at a vertex incident with $Mw$ wrong edges
the number of wrong edges available as opposite edges is $e-Mw$.

By~\eqref{H},
\[
 K+\tfrac12R^2=\frac{3n^2/8-E}{M^2}
       \le 16(3/8-.37)=.08 .
\]
Also $d_i^2=(\sum_{j\ne i}d_j)^2\le 3(R^2-d_i^2)$, so
\begin{equation}\label{small}
 K+R^2/2\le .08,\qquad d_i^2\le 3R^2/4\le .12,\qquad s_i>.65 .
\end{equation}
In particular $|d_i|<.35$. We have $H\le .005n^2$, so
$\Tz\le f(n)\le T$ by Lemma~\ref{balance} and~\eqref{ind}.

To separate the rounding error from the effect of the part sizes,
we measure the internal losses in this proof relative to the cubic
$Q$. Put
\[
 D_i=\frac{Q(|V_i|)-T(V_i)}{M^3},\qquad
 D=\sum_{i=0}^3D_i,\qquad
 \mathcal L=\frac{T-\Tz}{M^3}.
\]
Each $D_i$ is nonnegative by~\eqref{ind} and~\eqref{eq:arith}, since
$V_i$ is a proper subset of $V$. We have just seen that
$\mathcal L\ge0$. Moreover,
\begin{equation}\label{loss}
 \mathcal L\ge
 D+.8R^2-.4\sum_{i=0}^3d_i^3-\frac{\eta(n)}{M^3}
 \ge D+.16(4R^2-1.25t).
\end{equation}
For the first inequality, we have
\[
 \sum_{i<j}d_i d_j=-R^2/2,\qquad
 \sum_{i<j<k}d_i d_j d_k=\tfrac13\sum_i d_i^3.
\]
Here and in the next display the indices range over all four parts.
Both identities follow by expanding powers of $\sum_i d_i=0$,
using $\sum_{i\ne j}d_i^2d_j=-\sum_i d_i^3$ for the cubic identity.
In the expansion of the sum of the triple products of the $s_i$,
each $d_i$ occurs three times and each $d_i d_j$ twice. Hence
\begin{align*}
 \sum_{i<j<k}s_i s_j s_k
     &=4-R^2+\tfrac13\sum_i d_i^3,\\
 \frac{\sum_i Q(|V_i|)}{M^3}
     &=\frac{\sum_i(s_i^3-t^2s_i)}{15}
       =\frac{4+3R^2+\sum_i d_i^3-4t^2}{15}.
\end{align*}
Adding these expressions and subtracting $D$ gives $\Tz/M^3$.
Since $Q(n)/M^3=(64-4t^2)/15$, we have
\[
 \frac{Q(n)-\Tz}{M^3}=D+\frac45R^2-\frac25\sum_{i=0}^3d_i^3.
\]
The first inequality in~\eqref{loss} follows from $T\ge Q(n)-\eta(n)$.

For the second, $\sum_i d_i^3\le .35R^2$, so the two terms involving
the $d_i$ give at least $(.8-.4\cdot.35)R^2\ge .64R^2$. Moreover
$16\ceil{\log_4 n}\le n$ for $n\ge56$. This is immediate through
order $64$, and on each interval $4^j<n\le4^{j+1}$ with $j\ge3$
it follows from $16(j+1)\le4^j+1$. Thus~\eqref{eq:arith} gives
\[
 \frac{\eta(n)}{M^3}\le\frac{4t^2}{5}\ceil{\log_4 n}
 \le\frac{t}{5}.
\]
This proves~\eqref{loss}.

At each vertex $v$ translate the labels to put $v$ in class $0$
and write $d=d_0$. From now on, unqualified local sums run over
$1,2,3$. The entries of row $0$ sum to $1+d-t$, since the vertex
$v$ itself is excluded. The entries of $u$ sum to $w$. For $w>0$ put
\[
 z=1+d-t-\frac{q\cdot u}{w},\qquad
 A_v=2d+\frac w2-\frac{X}{4w}-\frac34(t+z).
\]
If we choose a wrong edge incident with $v$ uniformly at random,
its deviation is $j$ with probability $u_j/w$. Thus
\[
 z=\sum_j\frac{u_j}{w}\left(\sum_{h\ne j}q_h\right)\ge0 .
\]
This is the expected number, in units of $M$, of internal neighbours
whose edge to $v$ has a colour different from the chosen deviation.

Take $\theta=1/4$ in
Lemma~\ref{corr} and drop the nonpositive terms involving
$\norm\Delta^2$ and the $\ell_i$. In the sum over all vertices we
may replace $\sum_i s_i x_i$ by $(1+d)w$ by~\eqref{reverse}.
This replacement is made only in the sum. Since $n/(2M)=2$,
the resulting contribution at $v$, in units of $M^2$, is
\begin{align*}
 &\frac{w^2}{2}-(1-d)w+\frac{(1+d)w-X}{4}+\frac34 q\cdot u\\
 &\hspace{12mm}=\frac{w^2}{2}+2dw-\frac X4-\frac34w(t+z)=wA_v
              \qquad(w>0).
\end{align*}
If $w=0$, then $X=0$ and $u=0$, so the contribution is zero.
Dividing by one more factor of $M$, we obtain
\[
 \mathcal L\le\frac1M\sum_{v:w>0}w A_v,\qquad
 \frac1M\sum_{v:w>0}w=\frac{2e}{M^2}=2K.
\]
Here the second equality counts each wrong edge at both ends.

Choose $v$ maximising $A_v$ over the vertices with $w>0$. Such a
vertex exists since $e>0$. We have $0\le\mathcal L\le2K A_v$, which
first gives $A_v\ge0$ since $K>0$. We may now use $2K\le .16$ to
deduce $\mathcal L\le .16 A_v$. Together with~\eqref{loss} this yields
\begin{equation}\label{witness}
 A_v\ge0,\qquad A_v\ge4R^2-1.25t+D/.16.
\end{equation}
We keep this particular vertex $v$ fixed for the rest of the proof.

By~\eqref{deletion} and~\eqref{eq:arith},
\[
 \frac{L_v(V\setminus\{v\})}{M^2}\ge\frac{g(n-1)}{M^2}
   \ge \frac{(n-1)^2-1}{5M^2}=3.2-1.6t .
\]
In~\eqref{link} the term for wrong opposite edges is now
$(e-Mw)/M^2=K-tw$. Dropping the term $-\ell_0$ and using
$K\le .08-R^2/2$, we obtain
\begin{equation}\label{biglink}
 3.2-1.6t\le W+.08-R^2/2-tw-\sum_i\ell_i .
\end{equation}

Changing the label of $v$ to $j$ would change
$E$ by $M(C_j-C_0)$. By the maximality of $E$, column $0$ therefore
has largest sum. In particular,
\[
 C_j\le C_0=\sum_i t_i=\sum_i s_i-w=3-d-w .
\]
The row sums are $1+d-t,s_1,s_2,s_3$. Thus~\eqref{easyW} gives
\begin{align*}
 W&\le \tfrac12\bigg(\sum_{i=0}^3s_i^2-2(1+d)t+t^2\bigg)
          +\tfrac16\sum_{j=0}^3 C_j^2\\
  &=2+R^2/2-(1+d)t+t^2/2+\tfrac16\sum_{j=0}^3 C_j^2.
\end{align*}
On substituting in~\eqref{biglink}, the $R^2$ terms cancel and we find
\[
 \tfrac16\sum_{j=0}^3 C_j^2
 \ge 1.12+t(w+d-.6-t/2).
\]
Suppose $w\ge1$. Then $w+d-.6-t/2>1-.35-.6-1/28>0$, so
$\sum_{j=0}^3 C_j^2\ge6.72$. If $C_0\le1.8$, each of the four column
sums is at most $1.8$ and their total is $4-t\le4$. The sum of their
squares is therefore at most $2(1.8)^2+.4^2=6.64$. Indeed, we may
increase the total to $4$ and then transfer mass from a smaller entry
to a larger one until one is zero or the other is $1.8$.
This contradiction gives $C_0>1.8$, whence $w<1.2-d<1.55$.
Including the case $w<1$, we have proved
\begin{equation}\label{wbound}
                         0<w<1.55.
\end{equation}

Put $p=1+d-t-w=\sum_j(q_j-u_j)$. We have
\begin{align}
 W={}&3-2d+d^2-R^2/2+(2d-t)w+2\sum_i d_i x_i \notag\\
     &-2X+\norm u^2+2S+\tfrac12(p^2-\norm{q-u}^2).
 \label{expand}
\end{align}
Recall that $W$ counts pairs in a common row or column but in
distinct cells. There are three disjoint cases.

First, pairs in a single row $i\ne0$ contribute in total
\[
 \sum_i\big(t_i(y_i+z_i)+y_i z_i\big)
      =\sum_i s_i x_i-X+S.
\]
Secondly, consider pairs in different nonzero rows but in the same
column. Column $0$ contributes $\sum_{i<j}t_it_j$. In column $j\ne0$
the two relevant entries have sum $u_j$ and difference $\Delta_j$,
so their product is $(u_j^2-\Delta_j^2)/4$. By~\eqref{identity} the
contribution of all the nonzero columns in this case is
\[
 \tfrac14(\norm u^2-\norm\Delta^2)
      =\tfrac12\norm u^2-X/2+S .
\]
To evaluate the term for column $0$, use $t_i=s_i-x_i$ to obtain
\begin{align*}
 \sum_{i<j}t_i t_j
   &=\sum_{i<j}s_i s_j-\sum_i x_i(3-d-s_i)+\sum_{i<j}x_i x_j\\
   &=3-2d+d^2-R^2/2-(3-d)w+\sum_i s_i x_i+(w^2-X)/2 .
\end{align*}
In the second line we used
$2\sum_{i<j}s_i s_j=(3-d)^2-(3-2d+R^2-d^2)$.

Finally, the pairs involving row $0$ contribute
\[
 \tfrac12\big((1+d-t)^2-\norm q^2\big)+q\cdot u
   =\tfrac12\big((1+d-t)^2+\norm u^2-\norm{q-u}^2\big).
\]
The first term on the left counts pairs within that row and the
second counts pairs with just one vertex in it. Adding the three
counts, using $\sum_i s_i x_i=w+\sum_i d_i x_i$ and
\[
 \tfrac12\big(w^2+(1+d-t)^2\big)=\tfrac12p^2+(1+d-t)w,
\]
we obtain~\eqref{expand}. In particular the linear terms in $w$
combine to give $[2-(3-d)+(1+d-t)]w=(2d-t)w$.

For each $i=1,2,3$, row $i$ contains the whole of $V_i$, so
\eqref{failed} applies. Its three cell sizes in the original units
are $Mt_i,My_i,Mz_i$. Replace each of the three $f$-values by the
corresponding $Q$-value, subtract from $Q(|V_i|)$ and divide by $M^3$.
The linear terms of $Q$ cancel since $s_i=t_i+y_i+z_i$, giving
\begin{align*}
 D_i+s_i\ell_i
 &\ge \frac{s_i^3-t_i^3-y_i^3-z_i^3}{15}-t_i y_i z_i\\
 &=\frac{s_i t_i x_i}{5}+\bigg(\frac{x_i}{5}-t_i\bigg)y_i z_i\\
 &=\frac{s_i}{5}(s_i x_i-x_i^2)-(s_i-6x_i/5)y_i z_i .
\end{align*}
The middle line follows by expanding $(t_i+x_i)^3$ and
$x_i^3=(y_i+z_i)^3$. Divide by $s_i>.65$. Since the coefficient
of $y_i z_i$ is now at least $-1$ and $D_i\ge0$, summation gives
\[
 \sum_i\ell_i\ge
       \frac{w+\sum_i d_i x_i-X}{5}-S-\frac{D}{.65}.
\]
We used $\sum_{i=1}^3D_i\le D$ in the last term.

Insert this bound and~\eqref{expand} in~\eqref{biglink}.
The two occurrences of $-tw$ contribute $-2tw$, while the coefficient
of $\sum_i d_i x_i$ becomes $2-1/5=1.8$. The terms involving
$X,\norm u^2,S$ are bounded above by
\begin{align*}
 -2X+\norm u^2+3S+X/5
 &= -.3X+\tfrac14\norm u^2-\tfrac34\norm\Delta^2\\
 &\le -.3X+\tfrac14\norm u^2,
\end{align*}
where we used~\eqref{identity} once more. Subtracting $3.2-1.6t$
from both sides leaves
\begin{equation}\label{ineq}
\begin{aligned}
0\le{}&-.12+1.6t-2tw-w/5-.3X+\norm u^2/4-R^2+d^2+(2w-2)d\\
 &+1.8\sum_i d_i x_i+D/.65+\tfrac12(p^2-\norm{q-u}^2).
\end{aligned}
\end{equation}
We combine this estimate with~\eqref{witness}.

To eliminate $D$ and $R^2$, combine the two bounds in
\eqref{witness}. For $k\ge1/3$ and $k>w/5$ we have
\[
 kA_v-\tfrac13(4R^2-1.25t+D/.16)
 = (k-\tfrac13)A_v+\tfrac13\big(A_v-4R^2+1.25t-D/.16\big)\ge0 .
\]
Add this quantity to the right side of~\eqref{ineq}. The coefficient
of $D$ becomes $1/.65-1/.48<0$, so we can discard the term in $D$.
The coefficient of $R^2$ becomes $-7/3$. We use this negative term
to control the mixed sum in~\eqref{ineq}.

Indeed, $\sum_i d_i=-d$ and $\sum_i x_i=w$ on the three outside
rows. Subtracting the two means gives
\[
 \sum_i d_i x_i=-dw/3+\sum_i(d_i+d/3)(x_i-w/3).
\]
The sums of the squares of the centred coordinates are $R^2-4d^2/3$
and $X-w^2/3$, respectively. Cauchy's inequality therefore gives
\begin{align*}
 1.8\sum_i d_i x_i
 &\le -.6dw+1.8\sqrt{(R^2-4d^2/3)(X-w^2/3)}\\
 &\le -.6dw+\tfrac73(R^2-4d^2/3)+.35(X-w^2/3).
\end{align*}
For the last inequality use $4\cdot(7/3)\cdot.35\ge1.8^2$.
The $R^2$ terms now cancel. The coefficient of $d^2$ is
$1-(7/3)(4/3)=-19/9$, and the coefficient of $X$ is
$-.3+.35-k/(4w)<0$ by our choice of $k$. We can thus replace $X$
by its lower bound $w^2/3$. In particular,
\[
 \bigg(.05-\frac{k}{4w}\bigg)\frac{w^2}{3}
      -.35\frac{w^2}{3}+\frac{kw}{2}
 =-.1w^2+\frac{5kw}{12}.
\]
After collecting terms, the resulting upper bound reads
\begin{align*}
 0\le{}&-.12+(1.6+5/12)t-2tw-w/5-.1w^2+k(5w/12-3t/4)\\
       &+(-2+1.4w+2k)d-\tfrac{19}{9}d^2\\
       &+\tfrac14\norm u^2-\tfrac34kz
             +\tfrac12(p^2-\norm{q-u}^2).
\end{align*}

Since $q_j+u_j=C_j\le C_0$, multiplication by $u_j$ and
summation give
\[
 \norm u^2\le wC_0-q\cdot u=w(C_0-1-d+t+z).
\]
We also have $\norm u^2\le w^2$ since $u_j\ge0$ and $\sum_j u_j=w$.
Give these two bounds weights $2b$ and $1-2b$, respectively, where
$0\le b\le1/2$. As $C_0=3-d-w$, we get
\begin{align*}
 \frac{\norm u^2}{4}-\frac{3kz}{4}
 &\le \frac{w^2}{4}+\frac{bw}{2}(C_0-1-d+t+z-w)-\frac{3kz}{4}\\
 &=\frac{w^2}{4}-bw(w+d-1-t/2)-\bigg(\frac{3k}{4}-\frac{bw}{2}\bigg)z.
\end{align*}
If $0\le\lambda\le3k/4-bw/2$, the last term is at most $-\lambda z$
since $z\ge0$.

Cauchy's inequality applied after subtracting $\lambda u/w$ from
$q-u$ gives
\begin{equation}\label{cauchy}
 \frac{p^2-\norm{q-u}^2}{2}-\lambda z
 \le\frac{(p-\lambda)^2-\norm{q-u-\lambda u/w}^2}{2}
 \le \frac{(p-\lambda)^2}{3}.
\end{equation}
For the first inequality, twice the middle expression minus twice the
left-hand side is
\begin{align*}
 &2\lambda\left(-p+\frac{q\cdot u}{w}
                    -\frac{\norm u^2}{w}+z\right)
       +\lambda^2\left(1-\frac{\norm u^2}{w^2}\right)\\
 &\hspace{12mm}=(2\lambda w+\lambda^2)
                  \left(1-\frac{\norm u^2}{w^2}\right)\ge0,
\end{align*}
where $q\cdot u/w+z=1+d-t=p+w$. For the second inequality, the
three coordinates of $q-u-\lambda u/w$ sum to $p-\lambda$, so the
squared norm is at least $(p-\lambda)^2/3$.

For $w\le1$ use $\norm u^2\le w^2$ and take $\lambda=3k/4$.
For $w\ge1$ give positive weight to the column bound and take
$\lambda=0$. In particular, choose
\begin{equation}\label{choice}
 (k,b,\lambda)=
 \begin{cases}
 (14/15-3w/5,\ 0,\ .7-.45w), & 0<w\le1,\\
 (1/3,\ .3,\ 0), & 1\le w<1.55.
 \end{cases}
\end{equation}
In the first interval $k$ decreases linearly from $14/15$ to $1/3$,
and $\lambda=3k/4$. In the second, $bw/2<.2325<1/4=3k/4$.
In both cases $k\ge1/3>1.55/5>w/5$. Thus all the restrictions on
$k,b,\lambda$ hold, and either choice is valid at $w=1$.

The contribution $w^2/4$ raises the coefficient of $w^2$ from
$-.1$ to $.15$. Separating the term $-bwd$ from
$-bw(w+d-1-t/2)$ and using $p-\lambda=1-w-t-\lambda+d$, put
\begin{align*}
 y&=1-w-t-\lambda,\qquad L=-2+1.4w+2k-bw,\\
 B&=-.12+(1.6+5/12)t-2tw-w/5+.15w^2\\
  &\hspace{12mm}{}+k(5w/12-3t/4)-bw(w-1-t/2).
\end{align*}
Thus our upper bound, followed by maximisation over $d$, gives
\begin{equation}\label{quadratic}
 0\le B+Ld-\frac{19d^2}{9}+\frac{(y+d)^2}{3}
 \le B+\frac{y^2}{3}+\frac9{64}(L+2y/3)^2.
\end{equation}
Indeed, the terms depending on $d$ in the middle expression sum to
\[
 -\frac{16}{9}d^2+(L+2y/3)d
 =-\frac{16}{9}\left(d-\frac9{32}(L+2y/3)\right)^2
    +\frac9{64}(L+2y/3)^2 .
\]

For either choice in~\eqref{choice} the last expression
in~\eqref{quadratic} is convex in $w$ and $t$ separately.
In $B+y^2/3$ the coefficient of $t^2$ is $1/3$, and those of $w^2$
in the two cases are, respectively,
\[
 .15-\frac35\cdot\frac5{12}+\frac{(.55)^2}{3}
        =\frac1{1200},\qquad
 .15-.3+\frac13=\frac{11}{60}.
\]
The remaining term is a positive multiple of the square of an affine
function. For fixed $t$ it therefore suffices to take the two endpoints
of the $w$-interval. At each such endpoint it in turn suffices to take
$t=0$ and $t=1/14$. The exact endpoint values are given in Appendix~\ref{corners};
we use the closed rectangles, including the limiting values at $w=0$
and $w=1.55$.
All eight values are negative, contradicting~\eqref{quadratic}.
This proves $e=0$.

We shall use the following stronger bound in Section~\ref{stability}:
\begin{equation}\label{margin}
 B+\frac{y^2}{3}+\frac9{64}(L+2y/3)^2
 <-.008-.08(1-14t)(1-w)_+.
\end{equation}
At the corner $(w,t)=(0,0)$ the right-hand side is $-.088$ and
at the other seven corners it is $-.008$. The endpoint evaluations in Appendix~\ref{corners} give the strict
inequality at every corner. Subtracting the right-hand side preserves
convexity in each variable separately on each rectangle, so the same
endpoint argument proves~\eqref{margin} throughout.
\end{proof}

\section{Proof of the main theorem}\label{proofmain}

\begin{proof}[Proof of Theorem~\ref{main}]
\fin
The assertion for $n\le3$ is immediate. For $4\le n\le14$,
Appendix~\ref{base} gives the maximum and identifies all the
extremal colourings without a balanced proper split. In any proper
split of an extremal colouring, each part must itself be extremal.
Indeed, improving the colouring inside that part would increase the
total by the same amount, since no triangle meeting exactly two parts
is rainbow.

Let $n\ge15$ and assume the theorem for all smaller orders. The
construction in Section~\ref{intro} gives $F(n)\ge f(n)$. Take any colouring
with $T\ge f(n)$. The induction hypothesis applied to each proper
subset of $V$ gives~\eqref{ind}. Lemmas~\ref{partial}
and~\ref{fullassignment} give a full assignment with $E\ge\Phi(n)$.
Choose a full assignment maximising $E$. It still satisfies
$E\ge\Phi(n)\ge .36n^2$, so $H\le .015n^2$ by~\eqref{H}.

If $15\le n\le55$, Lemma~\ref{smalllemma} gives $e=0$. If $n\ge56$,
we have $\Phi(n)=.37n^2$ by~\eqref{good}, and Lemma~\ref{large}
gives $e=0$ as well. In the original units $s_i=|V_i|$,
Lemma~\ref{balance} now gives
\[
                f(n)\le T=\Tz\le P(s)\le f(n).
\]
Here $T=\Tz$ because there are no edges to correct. Equality throughout
forces a balanced proper split with $T(V_i)=f(s_i)$ for every $i$.
In particular $F(n)=f(n)$, and the induction hypothesis identifies
the extremal colourings in each part. Conversely any balanced proper
split with extremal colourings in its parts has exactly $f(n)$ rainbow
triangles by~\eqref{rec}. This completes the induction.
\end{proof}

\newpage
\section{Stability}\label{stability}

Throughout this section we use Theorem~\ref{main} in the form
$T(X)\le f(|X|)$ for every $X\subseteq V$. We first obtain a partition
for colourings whose deficit is $O(n)$.

\begin{lemma}\label{stable}
Every colouring of order $n\ge9$ with $T\ge f(n)-n/80$ admits a
balanced proper split. More generally, for every fixed $C>0$,
if $T\ge f(n)-Cn$ and $n$ is sufficiently large, there is a full
assignment with $e=O_C(1)$ and $s_i=n/4+O_C(1)$ for every $i$.
\end{lemma}

\begin{proof}
Put $\epsilon=(f(n)-T)/n$. For $\epsilon=0$ both assertions follow
from Theorem~\ref{main}, since the largest exceptional order is eight.
If $0<\epsilon\le1/80$, then $1\le f(n)-T\le n/80$, so $n\ge80$.
We treat this case and the case $0<\epsilon\le C$ for sufficiently
large $n$ together. In both cases $t=4/n\le1/20$ and
$4\epsilon t<.004$. Indeed, in the first case $4\epsilon t\le1/400$,
and in the second we can take $n$ large enough that $4Ct<.004$.

Lemma~\ref{partial} gives a partial assignment satisfying
$E\ge\Phi(N)=.37N^2+.30Nm$. As before, maximise $N$ subject to
this inequality and then maximise $E$. Suppose $m=n-N>0$.
The upper bound in Subsection~\ref{extend} used only the lower bound
on $E$ and maximality of $N$. Hence $m\le N/60$ and, for each
$v\notin A$,
\[
          L_v(A)\le\frac{239}{1200}N^2-.30Nm.
\]
In~\eqref{avg} we must now use $f(n)-\epsilon n$ in place of $f(n)$.
Since the bounds on $T(A)$ and $T(V\setminus A)$ are unchanged,
the same summation gives
\[
 \frac1m\sum_{v\notin A}L_v(A)
 \ge\frac{240}{1200}N^2-.30Nm+\frac{3N-m-1}{10}
                                  -\frac{\epsilon n}{m}.
\]
The two inequalities would require
\[
 \frac{\epsilon n}{m}\ge\frac{N^2}{1200}+\frac{3N-m-1}{10}.
\]
For $\epsilon\le1/80$ the left side is at most
$(N+m)/80<(3N-m-1)/10$. For $\epsilon\le C$ it is at most
$61CN/60$, whereas $N\ge60n/61$ tends to infinity. Both cases
give a contradiction. Thus $N=n$ and $E\ge.37n^2$.

Suppose $e>0$. Use the normalisation of Subsection~\ref{big}, so
$M=n/4$, $t=1/M$ and $K=e/M^2=et^2$. The bound~\eqref{small}
still holds. The difference $T-\Tz$ need no longer be nonnegative.
However, Lemma~\ref{balance} gives $f(n)-\Tz\ge0$, and the expansion
in~\eqref{loss} gives
\[
 \frac{f(n)-\Tz}{M^3}
   =D+.8R^2-.4\sum_{i=0}^3d_i^3-\frac{\eta(n)}{M^3}
   \ge D+.16(4R^2-1.25t).
\]
Choose $v$ maximising $A_v$ among the vertices incident with a
wrong edge. The correction lemma still gives
$\mathcal L=(T-\Tz)/M^3\le2KA_v$. As $\epsilon n/M^3=4\epsilon t^2$,
we have
\[
 0\le\frac{f(n)-\Tz}{M^3}
 =\mathcal L+4\epsilon t^2
 \le2K\left(A_v+\frac{2\epsilon}{e}\right).
\]
Thus the expression in parentheses is nonnegative. Using $2K\le.16$
and the preceding lower bound, we obtain
\[
 A_v+\frac{2\epsilon}{e}\ge0,\qquad
 A_v+\frac{2\epsilon}{e}\ge4R^2-1.25t+D/.16.
\]
These are the two inequalities of~\eqref{witness} with the same
additive correction.

Deletion at $v$ gives $L_v(V\setminus\{v\})\ge g(n-1)-\epsilon n$.
Dividing by $M^2$ now costs $\epsilon n/M^2=4\epsilon t$, so
\eqref{biglink} becomes
\[
 3.2-1.6t-4\epsilon t\le W+.08-R^2/2-tw-\sum_{i=1}^3\ell_i .
\]
The range~\eqref{wbound} still holds: if $w\ge1$, the
column estimate for $W$ gives
\[
 \sum_{j=0}^3 C_j^2
 \ge6\big[1.12+t(w+d-.6-t/2)-4\epsilon t\big]
 >6(1.12-.004)>6.64,
\]
since $d>-.35$ and $t\le1/20$. If the largest column sum $C_0$
were at most $1.8$, the sum of the squares would be at most
$2(1.8)^2+.4^2=6.64$. Hence $w=3-d-C_0<1.55$, which also holds
when $w<1$.

The estimates on $W$ and $\ell_i$ leading to~\eqref{ineq} involve
only the class sizes and the bounds on induced subgraphs. Thus the
right side of~\eqref{ineq} increases by $4\epsilon t$.
When we combine the two bounds at $v$, we now add
\[
 k\left(A_v+\frac{2\epsilon}{e}\right)
       -\tfrac13(4R^2-1.25t+D/.16)\ge0.
\]
The remaining estimates in Subsection~\ref{big} are unchanged. It follows
that the final upper bound in~\eqref{quadratic} increases by at most
\begin{equation}\label{extra}
                    4\epsilon t+\frac{2k\epsilon}{e}.
\end{equation}
In particular, by~\eqref{margin}, a necessary condition for $e>0$ is
\[
 .008+.08(1-14t)(1-w)_+
          <4\epsilon t+\frac{2k\epsilon}{e}.
\]
For fixed $C$ the right side is less than $.004+2C/e$ since
$k\le1$. Consequently $e<500C$.

For $\epsilon\le1/80$ we can exclude even a single wrong edge.
Indeed, $Mw\le e$, and the two choices of $k$ in~\eqref{choice}
can be written together as
\[
 k=\tfrac{14}{15}(1-w)_++\tfrac13\min\{w,1\}.
\]
Using $e\ge1$ on the first term and $\min\{w,1\}/e\le t$ on the
second, we bound~\eqref{extra} by
\[
 \frac{14}{3}\epsilon t+\frac{28}{15}\epsilon(1-w)_+
 \le\frac{7}{2400}+\frac{7}{300}(1-w)_+
 <.003+.024(1-w)_+.
\]
Since $.08(1-14t)\ge.024$, this contradicts the necessary condition
above. Thus $e=0$ when $\epsilon\le1/80$.

Return to the original units, so $s_i=|V_i|$ and $D_i=f(s_i)-T(V_i)$.
At most $e(n-2)$ triangles contain a wrong edge. By~\eqref{template},
\[
 0\le f(n)-P(s)+\sum_iD_i=f(n)-\Tz
       \le\epsilon n+e(n-2).
\]
Each term $f(n)-P(s)$ and $D_i$ is nonnegative. In the balancing
argument of Lemma~\ref{balance}, the largest size $a$ is at most
$2n/5$ and the smallest size $b$ is at most $n/4$. These bounds hold
at every subsequent move. If $a\ge b+2$, then by~\eqref{move} the gain in $P$ is at least
\[
 (a-b-1)(n-3a/2-b)\ge n-3n/5-n/4=.15n.
\]
When $\epsilon\le1/80$ we have $e=0$ and $f(n)-P(s)\le n/80$,
so no move is possible. For fixed $C$, both $f(n)-P(s)$ and
$\sum_iD_i$ are $O_C(n)$. Hence $O_C(1)$ moves suffice to balance
the sizes. Each move changes a given size by at most one, proving
$s_i=n/4+O_C(1)$.
\end{proof}

Let $d_{c,X}(v)$ count the neighbours of $v$ in $X$ joined to $v$
by an edge of colour $c$, and put $d_c(v)=d_{c,V}(v)$.

\begin{lemma}\label{colourdegree}
For each fixed $C>0$, if $T\ge f(n)-Cn$, then
\[
                       d_c(v)=n/3+o(n)
\]
uniformly in the colouring, the vertex $v$ and the colour $c$.
\end{lemma}
\begin{proof}
In the assignment given by Lemma~\ref{stable} we have
$D_i=O_C(n)=O_C(s_i)$ by the final estimate in its proof.
We may therefore apply the lemma again inside each part, using
a larger constant depending only on $C$. Fix a positive integer $j$.
Repeating the argument to depth $j$, every part at depth $l\le j$
has order $n/4^l+O_{C,j}(1)$, and each split introduces at most
$O_{C,j}(1)$ wrong edges. Indeed, at each step the new constant is
bounded in terms of the preceding one, and for fixed $j$ all orders
encountered tend to infinity with $n$.

Follow the parts containing $v$. At each step, exactly one of the
three other parts has prescribed colour $c$ to the part containing
$v$. The total contribution from these three parts at depth $l$
is therefore $n/4^l+O_{C,j}(1)$, allowing for all wrong edges there.
The sets of neighbours counted at different steps are disjoint.
Only the part containing $v$ at depth $j$ remains, so
\[
 \left|d_c(v)-\sum_{l=1}^j\frac{n}{4^l}\right|
          \le\frac{n}{4^j}+O_{C,j}(1).
\]
Since the sum equals $n(1-4^{-j})/3$, the upper limit of
$|d_c(v)/n-1/3|$, even after maximising over the choices above,
is at most $4/(3\cdot4^j)$. Letting $j$ tend to infinity completes the proof.\end{proof}

\begin{proof}[Proof of Theorem~\ref{gap}]
\fin
The first assertion of Lemma~\ref{stable} gives $h(n)>n/80$
for $n\ge9$. To obtain the asymptotic formula we first estimate
the cost of a wrong edge up to $o(n)$, then optimise this cost
over the colourings of its two incident parts.

Consider a wrong edge $xy$ with $x\in V_i$, $y\in V_j$ in the
first partition. Its prescribed colour is $i+j$. Write its actual
colour as $i+j+c$, where $c$ is the deviation, so $c\ne0,i+j$.
Start with the corrected colouring and restore the original colour of
$xy$ alone. For each vertex outside $V_i\cup V_j$ one rainbow
triangle is lost. For $z\in V_i\setminus\{x\}$ the edge $yz$ has
colour $i+j$, so $xyz$ becomes rainbow precisely when $xz$ has
colour $c$. The same argument applies in $V_j$. The net loss is
therefore exactly
\[
 n-s_i-s_j-d_{c,V_i}(x)-d_{c,V_j}(y).
\]
Lemma~\ref{colourdegree} applies inside each part because
$D_i=O_C(s_i)$. Since $s_i+s_j=n/2+O_C(1)$, the loss is
$n/2-n/6+o(n)=n/3+o(n)$.

Adding the individual losses gives the exact change on triples
containing at most one wrong edge. A triple containing two or more
wrong edges contributes a bounded error, and there are at most
$\binom e2=O_C(1)$ such triples. Since $e=O_C(1)$, the sum of the
$o(n)$ errors is still $o(n)$. By~\eqref{template},
\begin{equation}\label{firstorder}
 f(n)-T=f(n)-P(s)+\sum_iD_i+e\,n/3+o(n).
\end{equation}
If the sizes are unbalanced, the first move of Lemma~\ref{balance}
with $a,b=n/4+O_C(1)$ gives
\[
 f(n)-P(s)\ge (a-b-1)(n-3a/2-b)\ge 3n/8-O_C(1).
\]
Thus the cost of an imbalance exceeds that of one wrong edge to
first order.

An increase in the colour degree of $x$ or $y$ saves triangles in
this count, but may increase the corresponding internal deficit.
For $s\ge1$ put
\[
                B(s)=\max_{G,x,c}\{T(G)+d_c(x)-f(s)\},
\]
where $G$ ranges over the colourings of $K_s$, $T(G)$ is the number
of rainbow triangles in $G$, $x\in V(G)$ and $c$ is a colour. A
permutation of the colours lets us prescribe $c$ in this maximum.
Taking an extremal colouring and averaging the three degrees at
a vertex gives $B(s)\ge(s-1)/3$. Thus every maximising triple satisfies
\[
 0\le f(s)-T(G)=d_c(x)-B(s)\le d_c(x)-(s-1)/3\le 2(s-1)/3.
\]
Lemma~\ref{colourdegree} with $C=1$ now gives $d_c(x)=s/3+o(s)$,
so $f(s)-T(G)=o(s)$. For all sufficiently large $s$ this is at most
$s/80$, and Lemma~\ref{stable} gives a balanced proper split.

Write $s_i$ for the balanced part sizes of $s$. Then for
all sufficiently large $s$,
\begin{equation}\label{bonus}
                 B(s)=\max_{i\ne j}\{s_j+B(s_i)\}.
\end{equation}
Indeed, in a maximising triple let $x\in V_i$ and let $V_j$ be the
unique other part joined to $V_i$ in colour $c$. By~\eqref{rec} and~\eqref{template}
the four internal deficits add to the full deficit. Hence
\[
 B(s)=s_j+d_{c,V_i}(x)-D_i-\sum_{l\ne i}D_l\le s_j+B(s_i).
\]
Conversely, given $i\ne j$, use a maximiser for $B(s_i)$ inside
$V_i$ with distinguished colour $i+j$ and use extremal colourings
in the other three parts. This construction attains the value
$s_j+B(s_i)$ in the objective defining $B(s)$. Taking the maximum over
$i\ne j$ proves the reverse inequality in~\eqref{bonus}.

Let $s_i$ be the balanced part sizes of $n$. Then, for
all sufficiently large $n$,
\begin{equation}\label{minh}
      h(n)=\min_{i\ne j}\{n-s_i-s_j-B(s_i)-B(s_j)\}.
\end{equation}
Fix $i\ne j$ and choose a colour $c$ different from $i+j$.
In $V_i$ and $V_j$ take maximisers for $B(s_i)$ and $B(s_j)$
with distinguished colour $c$ and distinguished vertices $x,y$,
respectively. Use extremal colourings in the remaining two parts.
Form the proper split and change just $xy$ to colour $i+j+c$.
Before this change, the graph of colour $i+j+c$ has two components,
each consisting of two parts. Since $i+j+c\ne i+j$, the parts $V_i$
and $V_j$ lie in different components. The new edge joins them, and
no edge of this colour has been deleted. The resulting colour graph
is connected, so the colouring admits no proper split.

Adding the two internal deficits to the exact one-edge loss gives
\begin{align*}
 f(n)-T&=n-s_i-s_j-(d_{c,V_i}(x)-D_i)-(d_{c,V_j}(y)-D_j)\\
        &=n-s_i-s_j-B(s_i)-B(s_j).
\end{align*}
This proves the upper bound in~\eqref{minh}. In particular, using
$B(s)\ge(s-1)/3$ gives
\[
 h(n)\le n-\tfrac43(s_i+s_j)+\tfrac23=n/3+O(1).
\]

Now take a maximiser among colourings with no balanced proper split.
By this last bound we can apply~\eqref{firstorder} with $C=1$.
Unbalanced sizes would give $h(n)\ge3n/8-o(n)$, and $e\ge2$
would give $h(n)\ge2n/3-o(n)$. Both contradict the upper bound for
large $n$. Thus the sizes are balanced, and $e=0$ is excluded by
the restriction on the colouring. Hence $e=1$, proving the structural
assertion of the theorem.

For this unique wrong edge $xy$, use $i,j,c$ as in the one-edge count.
The count is exact and now gives
\[
 f(n)-T=n-s_i-s_j-(d_{c,V_i}(x)-D_i)-(d_{c,V_j}(y)-D_j)
                +\sum_{l\ne i,j}D_l .
\]
Each parenthesis is at most the corresponding value of $B$, and the
remaining deficits are nonnegative. This proves the reverse inequality
in~\eqref{minh}.

Put $U(s)=(s-1+\delta(s))/3$. By~\eqref{digits},
$U(1)=0$, $U(2)=U(3)=U(4)=1$ and, for $q\ge1$,
\[
 U(4q+r)=
 \begin{cases}
 q+U(q),&r=0,\\
 q+1+U(q),&r=1,\\
 q+1+U(q+1),&r=2,3.
 \end{cases}
\]
In fact the smaller argument in~\eqref{digits} is $q$ for $r=0,1$
and $q+1$ for $r=2,3$. The four successive increments starting at
$4q$ are $1$, $U(q+1)-U(q)$, $0$, $0$. By induction all increments
are either zero or one.

It follows that $U$ satisfies~\eqref{bonus} with $B$ replaced by
$U$ for every $s\ge4$. When $r=0$ all four sizes are $q$. When $r=1$
we can take the unique larger part as $j$, since
$q+1+U(q)\ge q+U(q+1)$. When $r=2,3$ at least two parts have the largest
size $q+1$ and we take these for $i,j$. In particular, if $a\ge b$
are the two largest sizes, counted with multiplicity, then
$U(s)=a+U(b)$.

This recurrence also identifies $U(s)$ as the largest colour degree
attained in an extremal colouring of order $s$. Indeed, the assertion
holds for $s\le3$, and in a balanced proper split the largest possible
colour degree is obtained by adding the size of the corresponding
outside part to a colour degree inside a part. We may prescribe the
colour by permuting the internal colours. By Theorem~\ref{main} we need
only check the four exceptional colourings in Table~\ref{exceptions}
as well. Their largest colour degrees are $2,2,3,3$, respectively,
and $U(6)=U(7)=U(8)=3$.

Choose $s_*\ge4$ such that~\eqref{bonus} holds whenever $s\ge s_*$.
For such $s$, comparison of the two maxima gives
\[
 |B(s)-U(s)|\le\max_i|B(s_i)-U(s_i)|.
\]
Induction bounds the left side by $\max_{1\le l<s_*}|B(l)-U(l)|$,
so $B(s)=U(s)+O(1)$. Substituting $U$ for $B$ in~\eqref{minh}
therefore changes the minimum by a bounded amount. Since $s+U(s)$
is increasing, the new minimum is attained at the two largest
balanced part sizes $a\ge b$ of $n$. Thus
\begin{align*}
 h(n)&=n-a-b-U(a)-U(b)+O(1)\\
     &=n-2U(n)+(a-b)-(U(a)-U(b))+O(1)\\
     &=n-\tfrac23\big(n-1+\delta(n)\big)+O(1)
       =\tfrac n3-\tfrac23\delta(n)+O(1).
\end{align*}
Here we used $U(n)=a+U(b)$ and $0\le U(a)-U(b)\le a-b\le1$.
\end{proof}

\section{Concluding remarks}\label{counts}

Lemma~\ref{flaglem} can be expressed in terms of induced paths
and four-cycles in auxiliary bipartite graphs. Let $K_n$ have a
three-edge-colouring with $T$ rainbow triangles.

Fix an edge $uv$, say red. Form a bipartite graph $B_{uv}$ whose
parts are the following disjoint subsets of $V\setminus\{u,v\}$,
\[
 X=\{x:c(ux)=\text{blue},\ c(vx)=\text{green}\},\qquad
 Y=\{y:c(uy)=\text{green},\ c(vy)=\text{blue}\},
\]
where $c$ denotes the edge-colouring. The edges of $B_{uv}$ are the
red pairs between $X$ and $Y$. Define $B_{uv}$ similarly for the other
two colours. Reversing $u,v$ only interchanges the two parts. Thus
$xy\in E(B_{uv})$ precisely when $\{u,v,x,y\}$ is a properly coloured
four-set with $x\in X$ and $y\in Y$.

Let $C$ and $P$ be the numbers of copies of $C_4$ and induced copies
of $P_4$, respectively, summed over all $B_{uv}$, once for each edge
$uv$. Copies are unlabelled. Write $K$ for the number of properly
coloured four-sets. For a rainbow triangle $\tau$, let $d_\tau$ count
the vertices completing it to such a four-set, and put
$M_j=\sum_\tau d_\tau^j$. For each properly coloured four-set $R$,
write $N_R,E_R,e_R$ for the counts in the assignment given by its roles.

\begin{lemma}\label{paths}
With this notation,
\begin{align*}
 \sum_R e_R&=P, & \quad\sum_R E_R&=4C+3M_2-6K=:\Gamma,\\
 \sum_R N_R&=M_2, & \sum_R N_R^2&=M_3+2P+2\Gamma .
\end{align*}
\end{lemma}
\begin{proof}
Fix $uv$ and abbreviate $B_{uv}$ to $B$. For $xy\in E(B)$ with
$x\in X$, $y\in Y$, put $R=\{u,v,x,y\}$. To have the role of $x$,
a vertex must belong to $X$ and see $y$ in red. This gives exactly
$N_B(y)$, including $x$ itself. Similarly, the role of $y$ is taken
by the vertices of $N_B(x)$. Choose
\[
                      x'\in N_B(y),\qquad y'\in N_B(x).
\]
Every pair in distinct role classes of a fixed $R$ occurs exactly
once in this count over $uv$ and $xy$. Indeed its two roles determine
the edge $xy$ of the root, and the two remaining root vertices give
the unique complementary edge $uv$.

First suppose that $x',y',x,y$ are four distinct vertices. If $x'y'$ is wrong, it is absent from $B$. The edges $x'y,yx,xy'$
form an induced path, since the two other possible chords lie within
parts of $B$. Conversely, the unique middle edge of an induced path
determines $xy$ and the bipartition determines the ends $x',y'$.
This proves $\sum_R e_R=P$. If $x'y'$ is correct, we obtain a
four-cycle. Each of its four edges may serve as $xy$, and this choice
determines the other vertices. These choices contribute $4C$ to
$\sum_R E_R$ (Figure~\ref{fig:extensions}).

For the remaining choices, if $x'=x$, there are $d_B(x)$ choices of $y'$, all correct. Similarly
$y'=y$ gives $d_B(y)$ choices, with one choice counted twice. For
fixed $uv$ the contribution is therefore
\[
 \sum_{xy\in E(B)}(d_B(x)+d_B(y)-1)
               =\sum_{z\in V(B)}d_B(z)^2-|E(B)|.
\]
Each $z\in V(B)$ gives a rainbow triangle $\tau=uvz$ and $d_B(z)$
is its number $d_\tau$ of completions. Each $\tau$ occurs for three
choices of $uv$. Also each proper four-set occurs for six choices of
$uv$, and for each choice supplies one edge of $B_{uv}$. Summing the
last display thus gives $3M_2-6K$. This proves the first line.

For each $x\in R$, the role class of $x$ consists of all completions
of $\tau=R\setminus\{x\}$. In particular it has size $d_\tau$.
The four classes are disjoint and there are $E_R+e_R$ crossing pairs.
It follows that
\[
 N_R=\sum_{\tau\subset R}d_\tau,\qquad
 N_R^2=\sum_{\tau\subset R}d_\tau^2+2(E_R+e_R).
\]
On summing over $R$, a given triangle $\tau$ occurs $d_\tau$ times
in either sum. This supplies the second and third moments, respectively,
and proves the second line.
\end{proof}

Let $J_R$ denote the value of $J$ at $R$. By~\eqref{H} and~\eqref{J},
\[
 n^2 J_R=2(3N_R^2/8-E_R)+.25N_R(n-N_R)-.0285N_R^2
         =.4715N_R^2+.25nN_R-2E_R.
\]
Each $R$ has $24$ orderings, all giving the same value of $J_R$.
The probability of each ordered quadruple is $n^{-4}$, and $J$ is
zero off the event of a proper root. Hence
\[
 \rho=\frac{6T}{n^3},\qquad
 \EE J=\frac{24}{n^4}\sum_R J_R.
\]
By Lemma~\ref{paths} we have
\begin{align*}
 \sum_R n^2J_R
 &=.4715(M_3+2P+2\Gamma)+.25nM_2-2\Gamma\\
 &=.4715M_3+.943P+.25nM_2-1.057\Gamma.
\end{align*}
Multiplying the bound of Lemma~\ref{flaglem} by $n^6$ and using
$2.44\cdot24=58.56$, we obtain the equivalent inequality
\[
 6n^3T+58.56\big(.4715M_3+.943P+.25nM_2-1.057\Gamma\big)<.394010n^6.
\]
For instance, in a properly coloured $K_4$ we have $K=1$,
$M_2=M_3=4$ and $C=P=0$. Its six correct pairs all come from the
term $3M_2-6K$ in $\Gamma$. Thus repeated vertices are essential in the finite inequality.
This representation is a reformulation of the certified inequality;
it does not provide an independent proof of Lemma~\ref{flaglem}.
The proof of that lemma remains the computer-assisted argument in
Appendix~\ref{checks}.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,line cap=round]
\foreach \s in {0,5.9}{
 \begin{scope}[shift={(\s,0)}]
 \coordinate (u1) at (0,1.18); \coordinate (u2) at (2.65,1.18);
 \coordinate (v1) at (0,0); \coordinate (v2) at (2.65,0);
 \draw[rededge,line width=.9pt] (u1)--(v1) (u2)--(v2);
 \draw[rededge,line width=2pt] (v1)--(v2);
 \ifdim\s pt=0pt
 \node at (1.325,-.67) {\small Induced $P_4$};
 \else
 \draw[rededge,line width=.9pt] (u1)--(u2);
 \node at (1.325,-.67) {\small $C_4$};
 \fi
 \foreach \p/\lab in {u1/{x'},u2/{y'},v1/{y},v2/{x}}
    \node[circle,draw,fill=white,inner sep=0pt,minimum size=17pt] at (\p) {\small $\lab$};
 \end{scope}}
\end{tikzpicture}
\caption{Two extensions of the edge $xy$ in $B_{uv}$. The pair $x'y'$
is wrong on the left and correct on the right.}
\label{fig:extensions}
\end{figure}

The inequality~\eqref{square} also has a direct counting proof. For a proper root $R$ we have $z=N_R/n$.
Multiplying~\eqref{square} by $n^5/6$ and collecting the $24$
orderings of each root gives $16\sum_R(2n-N_R)\le n^2T$. To see this directly, count pairs consisting of a proper four-set and a
triangle in it. This gives $\sum_\tau d_\tau=4K$. Hence
\begin{align*}
 n^2T-16\sum_R(2n-N_R)
   &=n^2T-32nK+16M_2\\
   &=\sum_\tau(n-4d_\tau)^2\ge0 .
\end{align*}
For the iterated construction with equal parts, a triangle meeting
three of the top parts has $d_\tau=n/4$ and contributes zero to the sum.

There is also a useful expression for the contribution $\Gamma_B$
of a single nonempty $B=B_{uv}$ to $\Gamma$. Counting ordered pairs
of common neighbours, with repetitions allowed, gives
\[
 \Gamma_B=\sum_{x,x'\in X}|N_B(x)\cap N_B(x')|^2
 \ \ge\ \frac{1}{|X|^2}\left(\sum_{y\in Y}d_B(y)^2\right)^2.
\]
Indeed, each ordered choice of $x,x'$ and two common neighbours $y,y'$
has the distinguished edge $xy$. The inequality is Cauchy's inequality,
since summing the common neighbourhood sizes counts the ordered pairs
of neighbours of each $y$. Equality holds for complete bipartite graphs.

\clearpage
\appendix
\section{Flag algebra certificates}\label{checks}

We prove Lemma~\ref{flaglem} for the sampling scheme of
Section~\ref{sec:flags}. The relevant colouring is that of the fifteen
pairs of \emph{positions} in the sample. Even when some sampled points
coincide, this is a three-edge-colouring of a complete graph on six
positions. We first express the left side of the lemma as the mean of
a function $Z$ of this colouring. We then add terms with nonnegative
mean so that the resulting function $Z^*$ has average less than
$.394010$ on each orbit under permutations of the positions and colours.

Number the positions $0,\ldots,5$. Independently of the sampled points,
choose a uniform permutation of the three colours and apply it to
all fifteen pairs. The events defining $\rho$ and $J$ are invariant
under this permutation. In this appendix only, we encode the three
colours by $0,1,2$ and write $c_{ij}$ for the colour of $ij$ after the
permutation.

Let $T_3$ be the indicator that $0,1,2$ form a rainbow triangle. The
event $\mathcal R$ occurs precisely when $T_3=1$ and
\[
        c_{01}=c_{23},\qquad c_{02}=c_{13},\qquad c_{03}=c_{12}.
\]
On this event, position $x\in\{4,5\}$ has role $i$ if
$c_{jx}=c_{ji}$ for all $j\in\{0,1,2,3\}\setminus\{i\}$.
In particular, there is no restriction on $c_{ix}$. Define four
indicators by the following table, setting all four equal to zero
off $\mathcal R$. The last column gives their conditional means on
$\mathcal R$, given the first four sampled points and the colour
permutation.
\begin{center}
\begin{tabular}{clc}
\toprule
 & Event at positions $4,5$ & Conditional mean\\
\midrule
$P_2$ & Both have roles & $z^2$\\
$S_2$ & Both have the same role & $\sum_i p_i^2$\\
$W_2$ & They have distinct roles $i,j$ and $c_{45}\ne c_{ij}$ & $\omega$\\
$I_1$ & Exactly one has a role & $2z(1-z)$\\
\bottomrule
\end{tabular}
\end{center}
The first, second and fourth entries follow from the conditional
independence of the two samples. The third is the definition of
$\omega$ and includes the test on the edge $45$.

Put
\begin{equation}\label{scalar}
 Z=T_3+2.44\big(W_2+S_2-.2785P_2+I_1/8\big).
\end{equation}
Since $\sum_i p_i=z$, the conditional mean of the expression in
parentheses on $\mathcal R$ is
\begin{align*}
 \omega+\sum_i p_i^2-.2785z^2+\tfrac14 z(1-z)
 &=\omega+\sum_i(p_i-z/4)^2-.0285z^2+\tfrac14 z(1-z)\\
 &=J .
\end{align*}
This conditional mean and $J$ are both zero off $\mathcal R$.
Taking expectations in~\eqref{scalar} gives
$\EE Z=\rho+2.44\,\EE J$.

We describe the elementary positivity argument behind the flag
calculation~\cite{R}. Prescribe one labelled colouring on the first
two or the first four positions. Call these the fixed positions.
Split the remaining positions into two sets of equal size. In each
set record the colours of the edges within the set and from the set
to the fixed positions, using the same rule on both sets. Denote the
two resulting indices by $i,j$.

For a rectangular integer matrix $R$ with one row for each possible
index, put $G=RR^{\mathsf T}/10^{10}$. The term associated with this
matrix is zero unless the prescribed labelled colouring occurs on the
fixed positions. When it occurs the term is $G_{ij}$. To see that the
term has nonnegative mean, condition on the actual points drawn at
the fixed positions and on the common permutation of the colours.
All remaining draws are still independent and uniform. The rule for
the indices ignores the edges between the two sets of remaining
positions. Consequently $i$ and $j$ are conditionally independent
and identically distributed, even though a point may be drawn more
than once. If their common conditional distribution is $\pi$, the
conditional mean when the prescribed colouring occurs is
\[
 \sum_{i,j}\pi_i\pi_j G_{ij}
 =\frac1{10^{10}}\sum_k\bigg(\sum_i R_{ik}\pi_i\bigg)^2\ge0 .
\]
Although the mean is nonnegative, individual entries $G_{ij}$
may be negative.

The certificate specifies one term with two fixed positions and
fifteen terms with four fixed positions. The indices in all matrices
start at zero.
\begin{itemize}
\item For the first matrix the prescribed colouring is $c_{01}=0$.
Use $(x,y)=(2,3)$ for the first index and $(x,y)=(4,5)$ for the
second. Write the two numbers $c_{0x}+3c_{1x}$ and $c_{0y}+3c_{1y}$
in increasing order, allowing equality, as $a\le b$. The index is
\[
                  3\left(\binom{b+1}{2}+a\right)+c_{xy}.
\]
Indeed, there are $\binom{b+1}{2}$ pairs with larger entry less
than $b$ and $a$ preceding pairs with larger entry $b$. As
$0\le a\le b\le8$ and $c_{xy}$ has three choices, the matrix has
$3\binom{10}{2}=135$ rows.
\item For each of the fifteen four-position representatives defined
below, prescribe that exact labelled colouring on $0,1,2,3$. Use
$\sum_{i=0}^3 3^i c_{ix}$ for $x=4,5$ as the two indices. Each of
these matrices has $3^4=81$ rows. Here a prescribed colouring may
be any representative, including an improper one. In contrast, the
indicators in~\eqref{scalar} are evaluated at every proper root,
whether or not it is a representative.
\end{itemize}
The file \texttt{gram.txt} gives the number of columns of each
matrix $R$, followed by its entries in row order. The first matrix
is followed by the other fifteen in order of increasing representative
code. Adding the sixteen terms to $Z$ gives $Z^*$. The preceding
calculation gives $\EE Z\le\EE Z^*$.

For $h=4,6$, list the pairs $(i,j)$, $0\le i<j<h$, in lexicographic
order. Encode their colours as the digits of a ternary integer, with
$c_{01}$ the units digit. The representative of an orbit under
permutations of the $h$ positions and global permutations of the three
colours is the colouring with least code. To find these representatives,
scan the integers from $0$ to $3^{\binom h2}-1$. Whenever an unmarked
integer is reached, retain it and mark the codes of all its images.
All previously marked codes belong to orbits already retained, and
the first code of every other orbit is unmarked when reached. This
gives $15$ representatives for $h=4$ and $4300$ for $h=6$.

The six positions are exchangeable, and the random permutation of
colours makes the distribution invariant under any global relabelling
of colours. Thus, conditional on an orbit of positive probability,
its members are equiprobable. For each six-position representative we
sum $10^{10} Z^*$ over the $6!\,3!=4320$ images, keeping multiplicities.
All members of the same orbit occur with equal multiplicity, since
the permutations taking the representative to a given image form a
coset of its stabiliser. We therefore divide by the same denominator
$4320\cdot10^{10}$ on every orbit.

This last calculation uses only integers. In particular, the contribution
of~\eqref{scalar} before adding the row inner products is
\[
 10^{10}T_3+24\,400\,000\,000(W_2+S_2)
       -6\,795\,400\,000P_2+3\,050\,000\,000I_1 .
\]
The largest orbit sum is attained at code $3579$ and equals
\[
 17\,021\,226\,959\,896
       =4320\cdot 10^{10}\cdot .394010-5\,040\,104.
\]
Every conditional mean of $Z^*$ on an orbit of positive probability
is therefore strictly less than $.394010$. Averaging over these
orbits proves $\rho+2.44\,\EE J=\EE Z\le\EE Z^*<.394010$,
as required in Lemma~\ref{flaglem}.\hfill$\square$

The program \texttt{flags.py} uses arbitrary precision arithmetic.
The independent check in \texttt{flags.cpp} uses signed $64$-bit
integers. The factors have at most $70$ columns, with entries of
absolute value at most $3\cdot10^6$. At most one four-position
representative can match an image, so there are at most two inner
products per image. Since $|Z|<5$, the sum of absolute values for
any orbit is bounded by
\[
 4320\big(2\cdot70\cdot(3\cdot10^6)^2+5\cdot10^{10}\big)
    <5.45\cdot10^{18}<2^{63}-1.
\]
No numerical tolerances enter the verification.

\section{Verification of the finite cases}\label{finiteappendix}
\subsection{The start of the induction}\label{base}

To determine the maximum and all equality cases up to order $14$,
we keep, at each smaller order, enough colourings to recover every
candidate at the next order by adding a vertex. Retaining just the
maximisers at each order would require an extra assertion about
deleting vertices from extremal colourings.

Initially set $b_j=f(j)$ for $3\le j\le14$. In the order
$j=14,13,\ldots,4$, replace $b_{j-1}$ by
\[
         \min\{b_{j-1},\,b_j-\floor{3b_j/j}\}.
\]
Suppose a colouring of $K_j$ has $t\ge b_j$ rainbow triangles.
The sum of its rainbow degrees is $3t$. Deleting a vertex of
minimum rainbow degree therefore leaves at least
\[
         t-\floor{3t/j}\ge b_j-\floor{3b_j/j}\ge b_{j-1}
\]
rainbow triangles. The first inequality holds because increasing $t$
by one increases $\floor{3t/j}$ by at most one. For instance, at order
six even $t=f(6)=12$ gives only six triangles by this deletion bound,
whereas $f(5)=7$.

Start with the unique two-vertex colouring up to permutation of colours.
For $j=3,\ldots,14$, extend each retained colouring of order $j-1$
by one vertex. Keep every extension with at least $b_j$ rainbow
triangles in which the new vertex has minimum rainbow degree, allowing
ties. By induction the list contains a representative of each colouring
with at least $b_j$ rainbow triangles. Indeed, deleting a vertex of
minimum rainbow degree gives a colouring represented
at the preceding step. Transporting the colours of the deleted edges
by the same vertex and colour permutations gives one of the extensions
of that representative. It passes both tests by construction. Since
$b_j\le f(j)$ and~\eqref{rec} gives a colouring with $f(j)$ triangles,
this list includes all maximisers.

Let $v$ be the new vertex. Suppose the edges from $v$ to a set $S$
of old vertices have already been coloured, with $r$ old vertices
remaining in a set $U$. Write $t_0$ for the number of rainbow
triangles among the old vertices and $t_1$ for those through $v$
and two points of $S$. For $x\in U$ and a colour $c$, let $g_x(c)$
count the $y\in S$ for which $vxy$ would be rainbow if $vx$ received
colour $c$. Every completion has at most
\[
             t_0+t_1+\sum_{x\in U}\max_c g_x(c)+\floor{r^2/3}
\]
rainbow triangles. The sum bounds the contribution with one endpoint
in each of $S,U$. For the last term, if the three colour classes
from $v$ into $U$ have sizes $r_1,r_2,r_3$, then at most
$\sum_{i<j}r_i r_j=(r^2-\sum_i r_i^2)/2\le r^2/3$ pairs in $U$
can contribute. Thus \texttt{base.py} can discard a partial colouring
as soon as this upper bound is less than $b_j$. At a completed
extension it checks the minimum rainbow degree condition directly.

The records are ordered as follows. Append
the new vertex last. For each permutation of the three colours, sort
the vertices lexicographically by their rainbow degree and their
degrees in the first and second colours, in that order, retaining
the previous order in a tie. Read the resulting colour matrix by
rows and take the least of the six matrices. Only identical complete
matrices are merged. The ordering need not identify every pair of
isomorphic colourings, since keeping several copies of the same type
cannot remove a candidate.

For each maximiser at order $j\ge4$, try each properly coloured
four-set as a set of representatives of the parts. Assign roles
as in Section~\ref{sec:flags}. Check that every vertex has a role,
that the part sizes differ by at most one and that every crossing
edge has the prescribed colour. These conditions suffice for a
balanced proper split. Conversely, if there is such a split, a
transversal of the four parts is properly coloured and its roles
recover the given parts. Finally, compare each remaining maximiser
with the examples in Table~\ref{exceptions} under all vertex and
global colour permutations, checking also that every listed type
occurs. The counts are as follows.
\begin{center}
\small\setlength{\tabcolsep}{5pt}
\begin{tabular}{l*{12}{r}}
\toprule
$j$ &3&4&5&6&7&8&9&10&11&12&13&14\\
\midrule
$b_j$ &1&3&6&11&18&28&42&59&81&108&140&178\\
Records &1&1&3&12&72&348&572&1552&1125&1572&69&3\\
Maximum &1&4&7&12&20&32&45&62&84&112&142&178\\
Exceptions &--&0&0&3&1&1&0&0&0&0&0&0\\
\bottomrule
\end{tabular}
\end{center}
Each maximum equals $f(j)$. The last row counts records attaining
that maximum without a balanced proper split. The three such records
at order six represent two types, the matching and the path.

As a check independent of the bound for unfinished extensions,
\texttt{base.cpp} tries every word of length $j-1$ on three colours
for each retained parent of order $j-1$. The number of words tried
is $\sum_{j=3}^{14}3^{j-1}a_{j-1}=1\,250\,076\,924$, where $a_2=1$
and $a_j$ is the number of records in the table. This check uses
intersections of components of two colour graphs to recover the
only possible proper split, as in the proof of Corollary~\ref{iteration}.

\subsection{Numerical bounds and partial assignments}\label{params}

For the remaining checks we return to the unscaled counts of
Subsections~\ref{extend} and~\ref{correct}. In particular,
$D_i=f(s_i)-T(V_i)$. We verify the numerical estimates for choosing
the initial parts, then exclude an unassigned vertex for
$15\le n\le79$. Appendix~\ref{smallfull} uses the same row estimate
to exclude a wrong edge when $15\le n\le55$.

For each integer $15\le n\le127$, compute $f(n)$ successively by
\eqref{rec}. To perform all comparisons in~\eqref{scalarcheck}
with integers, write
\[
 A_n=240f(n)+
 \begin{cases}15n,& n<80,\\12n,& n\ge80.\end{cases}
 \qquad
 r_n=\frac{A_n}{40n^3},\qquad
 q_n=\frac{2500A_n-39401n^3}{1525A_n}.
\]
Here $A_n$ is positive. The last two expressions follow by substitution in~\eqref{density}.
Comparing the resulting fractions by cross multiplication gives
\begin{center}
\small
\begin{tabular}{llcr}
\toprule
Range of $n$ & Quantity & Attained at & Value\\
\midrule
$15$--$127$ & minimum of $r_n$ & $22$ & $16785/42592$\\
$56$--$127$ & minimum of $q_n$ & $58$ & $1236184/57942375$\\
$80$--$127$ & minimum of $q_n$ & $86$ & $43467193/1937434725$\\
$80$--$127$ & maximum of $\frac{n(.0285-q_n)}{.2785+2q_n}$ &
 $122$ & $269973323102/144126846151$\\
\bottomrule
\end{tabular}
\end{center}
The first three values exceed $.394010,.0185,.0224$, respectively,
and the last is less than $2$, proving~\eqref{scalarcheck}.

The least integer satisfying $E\ge\Phi(N)$ is used in the enumeration.
In the first case of~\eqref{good} it is
$\ceil{(37N^2+30Nm)/100}$. The second case already gives an integer,
since the bound~\eqref{raw} before rounding was strict. In particular,
if the expression inside the floor in~\eqref{good} is an integer,
we must still add one. When testing~\eqref{cap} we use the threshold
for $N+1$ at the same fixed $n$. At $N=n-1$ and $56\le n\le79$,
this entails switching to the first case of~\eqref{good}.

Let row $i$ of the matrix at $v$ consist of a whole part $V_i$ of
size $s$, with the three off-diagonal entries $t,y,z$. We assume
\eqref{ind}, and all the parts under consideration are proper subsets
of $V$ by Lemma~\ref{balance}. Subtracting~\eqref{failed} from $f(s)$
shows that
\[
           D_i+s\ell_i\ge f(s)-f(t)-f(y)-f(z)-tyz .
\]
The left side is nonnegative. To use this information when the
coefficients of $D_i$ and $\ell_i$ are different, put
\begin{equation}\label{pen}
 \begin{aligned}
 F_i^*&=(f(s)-f(t)-f(y)-f(z)-tyz)_+,\\
 h_i(r,b)&=\min_{0\le j\le F_i^*,\,j\in\mathbb Z}
              \{bj+r(F_i^*-sj)_+\}\qquad(r,b\ge0).
 \end{aligned}
\end{equation}
If $\ell_i\le F_i^*$, take $j=\ell_i$ and use
$D_i\ge(F_i^*-sj)_+$. If $\ell_i>F_i^*$, take $j=F_i^*$, for which
the positive part vanishes since $s\ge1$. Both cases give
\begin{equation}\label{penb}
                 h_i(r,b)\le rD_i+b\ell_i .
\end{equation}
Thus the three cell sizes alone give a lower bound for this weighted
loss. One can either evaluate the full minimum or observe that the
function of $j$ in~\eqref{pen} is linear on either side of $F_i^*/s$
and nondecreasing to its right. Hence it suffices to try $0$,
$\floor{F_i^*/s}$ and $\ceil{F_i^*/s}$.

Let $a_1,a_2$ be the two largest part sizes, counted with multiplicity.
We have
\begin{equation}\label{coarse}
 T(A)-\Tz\le K(e):=e\big(2(a_1+a_2)-N\big)+\floor{e^2/3}.
\end{equation}
Indeed, take $\theta=1$ in~\eqref{correction}. At a vertex
whose own part has size $a$, we have $X\ge w^2/3$ and
\[
               aw+\sum_i s_i x_i=\sum_i(a+s_i)x_i
                              \le (a_1+a_2)w .
\]
Discarding the nonpositive terms in $\norm\Delta^2$ and $\ell_i$,
we therefore obtain
\[
 T(A)-\Tz\le\sum_{v\in A}\big((a_1+a_2-N/2)w+w^2/6\big).
\]
Each wrong edge is counted at its two ends, so $\sum_v w=2e$.
As $w\le e$, we also have $\sum_v w^2\le 2e^2$. Now~\eqref{coarse}
follows by integrality.

Assume $15\le n\le79$ and $m>0$. Choose an unassigned vertex $v$
maximising $L_v(A)$ and form its matrix. The row sums are $s_i$,
and its column sums satisfy~\eqref{cap}. Set
\[
             U=f(n)-f(m)-N\binom m2-me .
\]
This matrix must satisfy both
\begin{align}
 mW&\ge U-f(N),\label{partial1}\\
 mW-\sum_{i=0}^3 h_i(1,m)&\ge U-P(s)-K(e).\label{partial2}
\end{align}
Indeed, by~\eqref{avg}, our choice of $v$ and~\eqref{link},
\[
 U+me-T(A)
 \le\sum_{x\notin A} L_x(A)
 \le m L_v(A)
 \le m\bigg(W+e-\sum_{i=0}^3\ell_i\bigg).
\]
After cancelling $me$, first use $T(A)\le f(N)$ and drop the
nonnegative losses to obtain~\eqref{partial1}. Next substitute
$T(A)\le P(s)-\sum_i D_i+K(e)$ from~\eqref{template}
and~\eqref{coarse} into the same inequality. This gives
\[
      mW-\sum_{i=0}^3(D_i+m\ell_i)\ge U-P(s)-K(e).
\]
All four rows consist of whole parts, so~\eqref{penb} applies to
each of them with $r=1$ and $b=m$, proving~\eqref{partial2}.

For each $1\le N<n$ take all nonnegative integer quadruples $s$
of sum $N$ in nonincreasing order. Sorting the row sums is legitimate
because a simultaneous permutation of rows and columns preserves all
the tests. The order of the column sums relative to the rows must
still be allowed to vary. The number of crossing pairs is
\[
               e_0=\sum_{i<j}s_i s_j=(N^2-\norm s^2)/2 .
\]
Take every integer $\ceil{\Phi(N)}\le E\le e_0$, setting $e=e_0-E$.
We can omit $N$ altogether if $\ceil{\Phi(N)}>3N^2/8$.

For each such choice, take every ordered quadruple $C$ of nonnegative
integer column sums of total $N$ satisfying~\eqref{cap}. Since
$h_i(1,m)\ge0$, the two necessary inequalities force
$mW\ge\max\{U-f(N),U-P(s)-K(e)\}$. In view of~\eqref{easyW} we
need only retain choices for which
\[
 m(3\norm{s}^2+\norm{C}^2)
 \ge 6\max\{U-f(N),\,U-P(s)-K(e)\}.
\]
For each retained choice of row and column sums, \texttt{finite.py}
fills the rows in the order $3,2,1,0$. Each diagonal entry is zero.
In each of the first three rows try every possibility for the first
two off-diagonal entries within the remaining column capacities
and the current row sum. The row sum forces the third entry, which
must fit in its column. The last row consists of the remaining column
capacities, whose sum is its required size. Its diagonal entry must
still be zero. Every admissible matrix is generated, since at each
stage its first two available entries are among the choices tried.

For each completed matrix we evaluate $W$ by~\eqref{W} and test
\eqref{partial1} and~\eqref{partial2}. None of the $553\,375$
matrices satisfies both inequalities. This contradicts the existence
of the chosen vertex $v$ and completes the proof of
Lemma~\ref{fullassignment}.\hfill$\square$

\subsection{Full assignments at orders 15 through 55}\label{smallfull}

We prove Lemma~\ref{smalllemma}. Assume~\eqref{ind} and $15\le n\le55$.
We have $N=n$ and $E\ge\Phi(n)$. Suppose there is a wrong edge.
We apply the correction lemma and the deletion bound at a suitably
chosen vertex. Both tests depend only on the part sizes and the
last three rows of~\eqref{matrix}.

Put
\[
        B=\frac{n^2-\norm{s}^2}{2}-\ceil{\Phi(n)},\qquad
        G=f(n)-P(s).
\]
The first quantity is an upper bound for $e$, since there are
$(n^2-\norm{s}^2)/2$ crossing pairs and at least $\ceil{\Phi(n)}$
of them are correct. Thus $B\ge e>0$. We also have $G\ge0$ by
Lemma~\ref{balance}.

At each vertex $v$ use the translated labels of~\eqref{matrix},
so that its own part has label $0$ and size $a$. Write
$p(x,y,z)=xy+xz+yz$ and put
\begin{align*}
 P_v&=\sum_{i=1}^3 p(t_i,y_i,z_i)+z_2y_3+z_3y_1+z_1y_2,\\
 M_v&=P_v+p(x_1,x_2,x_3).
\end{align*}
The sum in $P_v$ counts pairs within a single outside row and in
different cells. The last three products count pairs from different
outside rows in the same nonzero column. Accordingly,
\[
 \sum_{i=1}^3 p(t_i,y_i,z_i)=\sum_i s_i x_i-X+S,\qquad
 z_2y_3+z_3y_1+z_1y_2=\tfrac14(\norm u^2-\norm\Delta^2).
\]
Adding $p(x_1,x_2,x_3)=(w^2-X)/2$ and using~\eqref{identity} yields
\[
 M_v=\sum_i s_i x_i-X+\tfrac12(w^2-\norm\Delta^2).
\]
On the other hand $T\ge f(n)$ and~\eqref{template} imply
$T-\Tz\ge G+\sum_i D_i$. Applying~\eqref{correction} with
$\theta=1$ now gives
\begin{equation}\label{sumtest}
 G+\sum_{i=0}^3 D_i+\sum_v\sum_{i=1}^3\ell_i
 \le\sum_v\big[M_v-(n/2-a)w\big].
\end{equation}

In the first sum on the left each original part occurs once. In
the double sum the row numbers are local to $v$. To combine the two
sums, apply~\eqref{penb} with $r=x_i$ and $b=B$ to the three whole
rows at $v$. For a fixed original part $V_j$, collect all the terms
$x_i D_j$ in which local row $i$ represents $V_j$. Their vertices
$v$ lie outside $V_j$, and $x_i$ counts the wrong edges from $v$
into $V_j$. Their sum of coefficients is exactly the number of
wrong edges incident with that part, which is at most $e\le B$.
Using $D_j\ge0$ gives
\[
 \sum_v\sum_{i=1}^3 h_i(x_i,B)
 \le B\bigg(\sum_{j=0}^3D_j+\sum_v\sum_{i=1}^3\ell_i\bigg).
\]
Multiplying~\eqref{sumtest} by $2B$ and using this bound shows that
the sum over $v$ of the left sides below is at least $2BG$,
whereas the sum of the right sides is $2eG\le2BG$.
Thus some vertex with $w>0$ satisfies
\begin{equation}\label{test1}
 B\big[2M_v-(n-2a)w\big]-2\sum_{i=1}^3 h_i(x_i,B)\ge Gw .
\end{equation}
Indeed, if $w=0$, then $x_i=0$ for each $i$, so $M_v=0$ and
$h_i(0,B)=0$. Both sides vanish at such vertices. Since $e>0$, the set
of vertices with $w>0$ is nonempty. If every such vertex failed
\eqref{test1}, the comparison of the sums would be reversed, even
if $G=0$.

Fix a vertex supplied by~\eqref{test1} and put $r=a-1$. The
contribution to $W$ of the outside rows alone is
$P_v+p(t_1,t_2,t_3)$, the extra term counting pairs in column $0$.
Pairs within row $0$ in different cells contribute
$(r^2-\norm q^2)/2$, and pairs between row $0$ and the outside rows
in a common column contribute $q\cdot u$. Thus the contribution
involving row $0$ is at most
\[
 \frac{r^2-\norm q^2}{2}+q\cdot u
 =\frac{r^2+\norm u^2-\norm{q-u}^2}{2}
 \le \frac{r^2+\norm u^2}{2}-\frac{(r-w)^2}{6}.
\]
Here $\sum_j(q_j-u_j)=r-w$, so Cauchy's inequality gives
$\norm{q-u}^2\ge(r-w)^2/3$. By~\eqref{deletion} and~\eqref{link},
\[
 f(n)-f(n-1)\le L_v(V\setminus\{v\})\le W+e-w\le W+B-w .
\]
Consequently our chosen vertex must also satisfy
\begin{equation}\label{test2}
 f(n)-f(n-1)\le P_v+p(t_1,t_2,t_3)+B-w
                 +\frac{r^2+\norm u^2}{2}-\frac{(r-w)^2}{6}.
\end{equation}
Both necessary inequalities are now independent of the entries $q$
in row $0$.

Take every unordered quadruple of part sizes of sum $n$ for which
$B\ge0$. For each distinct size choose one occurrence as $a$ and
order the three remaining sizes nonincreasingly. This loses no case.
Indeed, every permutation of the three nonzero elements of $\F$ is
an automorphism, since the sum of any two distinct nonzero elements
is the third. Applying this permutation to both labels and colours
preserves the tests. In particular it permutes the outside rows
and nonzero columns together.

For $i=1,2,3$, choose integers $0\le x_i\le s_i$ and
$0\le y_i\le x_i$. Put $t_i=s_i-x_i$ and $z_i=x_i-y_i$, imposing
$1\le w=x_1+x_2+x_3\le B$. Every outside row is specified by its
two wrong cells and the remaining correct cell, so this gives every
possibility at the selected vertex. The test~\eqref{test1} retains
$6002$ of the $718\,059$ matrices. None of these satisfies
\eqref{test2}, proving $e=0$.\hfill$\square$

\begin{table}[ht]
\centering
\caption{Counts for the finite checks. The partial columns give the
numbers of retained choices of row and column sums and of completed
matrices. The full columns count size tuples with a distinguished $a$,
outside matrices with $1\le w\le B$, and those passing~\eqref{test1}.
A dash indicates that Lemma~\ref{large} applies.}
\label{finitechecks}
\begin{tabular}{crrrrr}
\toprule
&\multicolumn{2}{c}{Partial}&\multicolumn{3}{c}{Full}\\
\cmidrule(lr){2-3}\cmidrule(lr){4-6}
$n$ & Margins & Matrices & Sizes & Matrices & Pass~\eqref{test1}\\
\midrule
$15$--$23$ &1062&29208&138&13054&417\\
$24$--$31$ &1758&52889&205&44728&1131\\
$32$--$39$ &1926&54007&247&110836&1402\\
$40$--$47$ &3084&112558&324&234650&2306\\
$48$--$55$ &4740&292423&336&314791&746\\
$56$--$63$ &156&12290&--&--&--\\
$64$--$79$ &0&0&--&--&--\\
\bottomrule
\end{tabular}
\end{table}

\subsection{Exact endpoint evaluations}\label{corners}

For the two choices of $(k,b,\lambda)$ in~\eqref{choice}, evaluate the expression
$B+y^2/3+9(L+2y/3)^2/64$ in~\eqref{quadratic} at the
endpoints in $w$ and $t$. The eight values, computed by exact rational
arithmetic, are as follows.
\[
\begin{array}{ccrr}
\toprule
\text{Choice in \eqref{choice}} &w &t=0&t=1/14\\
\midrule
1&0&-143/1600&-499/58800\\
1&1&-511/57600&-28999/2822400\\
2&1&-1351/57600&-68479/2822400\\
2&1.55&-213359/23040000&-67453391/1128960000\\
\bottomrule
\end{array}
\]

The values are strictly negative and also establish the stronger corner
inequalities used for~\eqref{margin}. The proof of separate convexity is
given in Subsection~\ref{big}.

\newpage
\subsection{Verification files}

In the \texttt{check} directory of the accompanying archive, run
\texttt{python3 verify.py} with Python 3.9 or later. The programs
\texttt{flags.py}, \texttt{base.py} and \texttt{finite.py} verify the
flag bound, the induction base and the finite checks in
Appendix~\ref{finiteappendix}, respectively.
The program \texttt{corners.py} evaluates the eight corner values in
Appendix~\ref{corners}. With a C++17 compiler, the command
\mbox{\texttt{python3 verify.py {-}{-}cross-check}} repeats the first
three checks with separate implementations. In particular,
\texttt{finite.cpp} fills the partial matrices by columns and
enumerates the full test by distributing $w$ directly among the six
wrong cells. The counts in Table~\ref{finitechecks} agree in the
two implementations.

\end{document}